\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{geometry}
\usepackage[section]{placeins}
\usepackage{float}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{framed}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,fit,backgrounds}
\definecolor{hand}{HTML}{D0E8D0}
\definecolor{lit}{HTML}{D9D9D9}
\definecolor{mainfree}{HTML}{EAF5EA}
\usepackage{hyperref}
\definecolor{linkcolor}{HTML}{0F4F9E}
\hypersetup{
  colorlinks=true, linkcolor=linkcolor, citecolor=linkcolor, urlcolor=linkcolor,
  pdfauthor={Adrien Portier},
  pdftitle={No Explicit Formula for Black-Scholes Implied Volatility or Generalized Inverse Gaussian Quantiles}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{example}{Example}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]

\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}

\newcommand{\GIG}{\mathrm{GIG}}
\newcommand{\IG}{\mathrm{IG}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\KK}{\mathbb K}
\newcommand{\LL}{\mathbb L}
\newcommand{\MM}{\mathbb M}
\newcommand{\FF}{\mathbb F}
\newcommand{\dd}{\,\mathrm{d}}

\title{No Explicit Formula for Black--Scholes Implied Volatility\\ or Generalized Inverse Gaussian Quantiles}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}}
\date{25 December 2026}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}
\providecommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}

\providecommand{\cointerval}[2]{\mathopen{[}#1,#2\mathclose{[}}
\begin{document}

\maketitle

\begin{abstract}
We prove that two classical quantities admit no explicit formula: Black--Scholes implied volatility and the median of the generalized inverse Gaussian distribution with index $p\ne0$. For every strike different from the forward price, implied volatility is not an explicit function of the option price. It is not an explicit function of the strike, of the price of the underlying asset, or of the interest rate either. Admitting the implied volatility at all other strikes as a known function of the price does not yield a formula. As a function of the option price or of the strike, implied volatility satisfies an algebraic differential equation of order two and none of lower order. Here an explicit formula means an expression built in finitely many steps from algebraic operations, elementary functions, antiderivatives, Bessel and hypergeometric functions, the standard normal distribution function and its inverse, and more generally solutions of first-order algebraic differential equations and linear differential equations of arbitrary order. In this broad sense, our result resolves the question posed by S.~Gerhold in \emph{Can there be an explicit formula for implied volatility?} (Appl. Math. E-Notes, 2013). The proof relies on the fact that implied volatility is, up to a simple transformation, a quantile of an inverse Gaussian distribution (W.~Schadner, arXiv:2604.24480, 2026). More generally, we determine for which densities proportional to $x^{p-1}e^{S(x)}$, where $S$ is a polynomial in $x$ and $1/x$, the quantile function is explicit. For the $\chi^2$ distribution with $\nu$ degrees of freedom, this holds if and only if $\nu=1$ or $\nu$ is even. As a function of its shape parameter, a quantile of the gamma distribution has no explicit formula, even if the gamma function is admitted.
\end{abstract}



\section{Introduction}\label{sec:intro}

\subsection{The question}\label{subsec:iv}

A \emph{call option} is a contract that gives the holder the right, but not the obligation, to buy an asset at maturity $T$ for a price $K$ fixed today, the \emph{strike}. If the asset price at maturity $T$ is $S_T$, the payoff at maturity is $\max(S_T-K,0)$. In the model of Black and Scholes~\cite{BlackScholes1973}, $S_T=F\,e^{\sigma\sqrt T\,N-\sigma^2T/2}$, where $N$ is a standard normal random variable, $F$ is the forward price of the asset, and $\sigma>0$ is its \emph{volatility}. Let $r$ be the interest rate to maturity $T$, so that one unit of currency at maturity $T$ is worth $e^{-rT}$ today, and let $\Phi$ denote the standard normal distribution function. The option price today is
\begin{equation}\label{eq:bs-usual}
C=e^{-rT}\,\EE\big[\max(S_T-K,0)\big]=e^{-rT}\big(F\,\Phi(d_1)-K\,\Phi(d_2)\big),\qquad
d_{1,2}=\frac{\log(F/K)\pm\frac12\sigma^2T}{\sigma\sqrt T}.
\end{equation}
This formula determines $C$ when volatility $\sigma$ is known. In practice, $C$ is observed in the market along with $F$, $r$, $K$, and $T$, whereas $\sigma$ is not. The value of $\sigma>0$ that solves~\eqref{eq:bs-usual} is the \emph{implied volatility}. It is the standard convention for quoting and comparing option prices, and is routinely computed by numerical inversion. Equation~\eqref{eq:bs-usual} defines implied volatility for any arbitrage-free market price, whether or not the underlying asset actually follows the Black--Scholes model.

Gerhold asked whether the Black--Scholes formula can be inverted in closed form, in the title of~\cite{Gerhold2013}, \emph{Can there be an explicit formula for implied volatility?}, and established a first negative result: as a function of the underlying price, strike, and option price, implied volatility is not $D$-finite. As he noted, non-$D$-finiteness does not exclude all explicit expressions. We prove that the answer is negative within a broad class of formulas that contains all standard special functions.

Three dimensionless combinations of the variables suffice:
\begin{equation}\label{eq:variables}
k\triangleq\log\frac KF,\qquad c\triangleq\frac{e^{rT}C}F,\qquad v\triangleq\sigma\sqrt T .
\end{equation}
Here $k$ is the log-strike (log-moneyness), $c$ is the normalized price in units of $e^{-rT}F$, and $v$ is the total volatility. Equation~\eqref{eq:bs-usual} then becomes
\begin{equation}\label{eq:bs}
c=c_k(v),\qquad\text{where}\qquad c_k(v)\triangleq\Phi\left(-\frac kv+\frac v2\right)-e^k\,\Phi\left(-\frac kv-\frac v2\right) .
\end{equation}
Every arbitrage-free call option has a unique implied volatility. Indeed, $S_T$ is positive with mean $F$, so $\max(F-K,0)<\EE[\max(S_T-K,0)]<F$; for every strike, the normalized call price satisfies the no-arbitrage bounds
\begin{equation}\label{eq:arbitrage}
\max(0,1-e^k)<c<1 .
\end{equation}
As $v$ increases from $0$ to $\infty$, $c_k(v)$ increases strictly from $\max(0,1-e^k)$ to $1$. Consequently, each admissible price corresponds to a unique total volatility $v>0$, which we denote by $v(k,c)$. The notation of the paper is collected in Table~\ref{tab:notation} at the end of this introduction.

\subsection{What is an explicit formula?}\label{subsec:main}

To prove that no formula exists, one must first specify what counts as a formula. Equation~\eqref{eq:bs} defines $v(k,c)$ implicitly, but it does not furnish an explicit formula for obtaining $v$ from $k$ and $c$. An explicit formula starts from the independent variable and constants, and produces the result in finitely many steps of prescribed types. The pricing formula~\eqref{eq:bs-usual} has this form: one computes $d_1$ and $d_2$ using a logarithm, sums, products, and quotients, applies $\Phi$ twice, and combines the results.

Whether a formula exists depends on the operations that are allowed. For instance, by a classical theorem of Liouville (see Rosenlicht~\cite{Rosenlicht1972}), $\int_0^\omega e^{-t^2}\dd t$ cannot be expressed using exponentials, logarithms, and roots alone, yet it becomes explicit once $\Phi$ is admitted. Because enlarging the set of admissible operations strengthens any nonexistence theorem, we adopt a wide definition.

\begin{definition}[Explicit function]\label{def:explicit}
A function of a variable $\omega$ is \emph{explicit} if it can be obtained from $\omega$ and constants in finitely many steps, each of one of the following four types.
\begin{enumerate}
\item \emph{Algebraic operations:} sums, products, quotients, roots, and more generally solutions of polynomial equations whose coefficients are functions already obtained. Example: $\sqrt{1+\omega^2}$.
\item \emph{First-order differential equations:} a new function $y$ related to its derivative $y'$ by a nonzero polynomial equation whose coefficients are functions already obtained. Examples: $y=e^\omega$ ($y'=y$), $y=\log\omega$ ($\omega y'=1$), $y=\tan\omega$ ($y'=1+y^2$), and every antiderivative $y=\int g$ of a function $g$ already obtained ($y'=g$), even when the integral admits no elementary closed form.
\item \emph{Linear differential equations of arbitrary order,} whose coefficients are functions already obtained. Examples: $y=\sin\omega$ ($y''=-y$) and the modified Bessel function $y=K_p(\omega)$ ($\omega^2y''+\omega y'=(\omega^2+p^2)\,y$).
\item \emph{The standard normal distribution:} applying $\Phi$ or $\Phi^{-1}$ to a function already obtained.
\end{enumerate}
\end{definition}

These steps may be combined in any order and in any finite number. For example, $e^{\sqrt\omega}$ is explicit: the first step gives $\sqrt\omega$ (type~1), and the second gives $y=e^{\sqrt\omega}$ (type~2), since $y'=y/(2\sqrt\omega)$. The function $1/\cos\omega$ is explicit as well: $\cos\omega$ solves the linear equation $y''=-y$ (type~3), and a quotient is a step of type~1. It satisfies no linear differential equation with polynomial coefficients, because it has infinitely many poles. In particular, \emph{every expression, however long, built from algebraic operations, the functions $\exp$, $\log$, $\sin$, $\cos$, $\tan$ and their inverses, antiderivatives, Lambert, elliptic, Airy, Bessel, and hypergeometric functions with constant parameters, and $\Phi$ and $\Phi^{-1}$, is explicit.} Thus the class is far larger than what is ordinarily meant by a closed-form expression.

The question concerns functions rather than individual numbers. For fixed values of $k$ and $c$, implied volatility is simply a constant, and all constants are allowed; we ask for a single expression that remains valid as a variable moves over an interval. The absence of such a formula does not prevent computing implied volatility to arbitrary accuracy: it means that no exact expression can be obtained in finitely many steps of types~1--4.

\subsection{The implied volatility has no explicit formula}\label{subsec:noiv}

With Definition~\ref{def:explicit} in place, we can state our main nonexistence result for Black--Scholes implied volatility. Away from the money, no explicit formula exists as a function of the option price, of the strike, or of the forward price, when the other data are fixed.

\begin{mainresult}
\begin{theorem}[No explicit formula for implied volatility]\label{thm:iv}
Let $F>0$ be the forward price of an asset, $K>0$ the strike, $T>0$ the maturity, and $C$ the call price at interest rate $r$. Put $k\triangleq\log(K/F)$ and $c\triangleq e^{rT}C/F$. Assume $\max(0,1-e^k)<c<1$. Let $v(k,c)\triangleq\sigma\sqrt T$ be the total implied volatility, the unique $v>0$ such that the Black--Scholes price equals $c$:
\[
c=\Phi\left(-\frac kv+\frac v2\right)-e^k\,\Phi\left(-\frac kv-\frac v2\right),
\]
where $\Phi$ is the standard normal distribution function.
\begin{enumerate}
\item[\textup{(i)}] \textup{(The price varies.)} For every strike $K\ne F$, the implied volatility is not an explicit function of the option price: $c\mapsto v(k,c)$ is not explicit, in the sense of Definition~\ref{def:explicit}, on any interval.
\item[\textup{(ii)}] \textup{(The strike varies.)} For every $c\in\oointerval{0}{1}$, $k\mapsto v(k,c)$ is not explicit on any open subinterval of $k>\log(1-c)$.
\item[\textup{(iii)}] \textup{(The forward price varies.)} Let $K$, $T$, $r$, and $C$ be fixed. Then $v\big(\log(K/F),\,e^{rT}C/F\big)$ is not an explicit function of $F$ on any open subinterval of $e^{rT}C<F<e^{rT}C+K$.
\end{enumerate}
\end{theorem}
\end{mainresult}

The theorem applies equally to put options. In part~(i), put--call parity at fixed strike shifts the price by a constant. Moreover, the put price in units of $e^{-rT}K$ equals $c_{-k}(v)$, with $-k=\log(F/K)$. Parts~(ii) and~(iii) therefore hold for puts, with the roles of $F$ and $K$ exchanged.

In terms of the spot price $S_0$ of the asset, $F=S_0e^{rT}$. The theorem then covers all the data of an option.

\begin{corollary}[Each variable separately]\label{cor:variables}
Let $\sigma(C,K,S_0,r,T)$ be the implied volatility of a call option on an asset with spot price $S_0$ and forward price $F=S_0e^{rT}$. Fix all variables but one, and let the remaining one vary in an interval on which the price is arbitrage-free. Then $\sigma$ is not an explicit function
\begin{enumerate}
\item[\textup{(i)}] of the option price $C$ if $K\ne F$;
\item[\textup{(ii)}] of the strike $K$, of the spot price $S_0$, or of the interest rate $r$;
\item[\textup{(iii)}] of the maturity $T$ if $r\ne0$.
\end{enumerate}
\end{corollary}

\begin{proof}
Here $c=C/S_0$ and $k=\log(K/S_0)-rT$. The variable $C$ corresponds to Theorem~\ref{thm:iv}(i), and $S_0$ to Theorem~\ref{thm:iv}(iii). When $K$, $r$, or $T$ varies, $c$ is fixed, and $k$ is an affine function of $\log K$, of $r$, or of $T$ with nonzero slope. Since $\sigma=v(k,c)/\sqrt T$, an explicit formula for $\sigma$ would give an explicit formula for $k\mapsto v(k,c)$, contrary to Theorem~\ref{thm:iv}(ii).
\end{proof}

If $r=0$, then $k$ and $c$ do not depend on $T$, and $\sigma=v(k,c)/\sqrt T$ is explicit in $T$ for a trivial reason.

At the money ($K=F$), the Black--Scholes equation inverts directly to the classical formula $v(0,c)=2\,\Phi^{-1}\big(\frac{1+c}2\big)$. By Theorem~\ref{thm:iv}, no analogous expression exists for any other strike, even though the graphs look qualitatively similar (Figure~\ref{fig:volatility}). The formula at the money uses the function $\Phi^{-1}$, which is itself the solution of an inversion problem. One may therefore ask whether the implied volatility at one strike becomes explicit when the implied volatility at other strikes is admitted as a known function. The answer is negative.

\begin{mainresult}
\begin{theorem}[One strike gives no formula for another]\label{thm:strikes}
Let $k\ne0$. Add to Definition~\ref{def:explicit} a fifth type of step: applying the function $c\mapsto v(k',c)$, for any real $k'$ with $|k'|\ne|k|$, to a function already obtained. Then $c\mapsto v(k,c)$ still cannot be obtained from $c$ and constants in finitely many steps, on any interval.
\end{theorem}
\end{mainresult}

The strikes with $k'=-k$ are excluded because $v(-k,c)=v\big(k,1-e^k(1-c)\big)$, by~\eqref{eq:parity} below.

\begin{corollary}[Minimal differential order]\label{cor:iv-order}
At fixed $k\ne0$, the minimal order of a nonzero polynomial-coefficient algebraic differential equation for $c\mapsto v(k,c)$ is two. At any fixed $c\in\oointerval{0}{1}$, the minimal order for $k\mapsto v(k,c)$ on any open subinterval of its domain is also two.
\end{corollary}

The two explicit second-order equations are derived alongside the proof in Section~\ref{subsec:proofs}.

\begin{remark}\label{rem:iv-dichotomy}
Definition~\ref{def:explicit} admits $\Phi^{-1}$, so the classical formula at the money is explicit. The difference between $K=F$ and $K\ne F$ is therefore not due to the exclusion of $\Phi^{-1}$. The definition does not admit the solutions of all nonlinear differential equations of order two. If it did, the question would be empty, because implied volatility itself solves such an equation by Corollary~\ref{cor:iv-order}. Corollary~\ref{cor:iv-order} also shows how Theorem~\ref{thm:iv} strengthens Gerhold's non-$D$-finiteness theorem~\cite{Gerhold2013}. Non-$D$-finiteness excludes linear differential equations with polynomial coefficients, whereas implied volatility does satisfy a simple nonlinear algebraic differential equation of order two in each variable. Theorem~\ref{thm:iv} shows that order two is minimal and cannot be reduced to any finite tower of first-order nonlinear equations, linear equations of arbitrary order, and evaluations of $\Phi$ or $\Phi^{-1}$.
\end{remark}

\begin{figure}[!htb]
\centering
\includegraphics[width=.97\textwidth]{figures/fig_volatility.pdf}
\caption{The implied volatility $v(k,c)$. Left: as a function of the price $c$ for four strikes; each curve is the inverse of the Black--Scholes formula, and the curve for $K/F=\frac12$ starts at the lower arbitrage bound $c=\frac12$. Center: as a function of the strike for three values of $c$. Right: as a function of the forward price for three values of $c_K=e^{rT}C/K$; the volatility tends to $\infty$ as $F$ decreases to $e^{rT}C$. The cases that admit an explicit formula are shown in orange: the dashed curve $K=F$ on the left, and single points on the other two panels.}
\label{fig:volatility}
\end{figure}

\subsection{The generalized inverse Gaussian distribution}\label{subsec:gig}

The proof of Theorem~\ref{thm:iv} relies on a probabilistic interpretation of the Black--Scholes price. The generalized inverse Gaussian distribution $\GIG(p,a,b)$, with $p\in\mathbb{R}$ and $a,b>0$, has density
\begin{equation}\label{eq:density}
f(x)\triangleq\frac{1}{Z}\,x^{p-1}\exp\left(-\frac12\left(ax+\frac bx\right)\right),\qquad x>0,\qquad
Z\triangleq2\left(\frac ba\right)^{p/2}K_p\big(\sqrt{ab}\big),
\end{equation}
where $K_p$ is the modified Bessel function of the second kind; see J{\o}rgensen~\cite{Jorgensen1982}. The family includes several classical distributions. The inverse Gaussian distribution $\IG(\mu,\lambda)$, with mean $\mu$ and shape $\lambda$, is $\GIG(-\frac12,\lambda/\mu^2,\lambda)$, the distribution of the first passage time of a Brownian motion with positive drift. The reciprocal inverse Gaussian distribution corresponds to $p=\frac12$, and the hyperbola distribution to $p=0$. The density~\eqref{eq:density} remains integrable for $b=0$ if $p>0$ and for $a=0$ if $p<0$; these limiting cases are the gamma distribution with shape $p$ and the inverse gamma distribution with shape $-p$.

It is well known that, as a function of total variance $v^2$, the Black--Scholes price is the distribution function of a last passage time of Brownian motion with drift; see Bentata and Yor~\cite{BentataYor2008} and Madan, Roynette, and Yor~\cite{MadanRoynetteYor2008}. Schadner~\cite{Schadner2026a} observed that implied volatility is therefore, up to a simple transformation, a quantile of an inverse Gaussian distribution. Let $c_{\min}\triangleq\max(0,1-e^k)$ be the lower arbitrage bound~\eqref{eq:arbitrage}, and define the relative prices
\begin{equation}\label{eq:relative}
\bar c\triangleq\frac{c-c_{\min}}{1-c_{\min}},\qquad \bar c_k(v)\triangleq\frac{c_k(v)-c_{\min}}{1-c_{\min}},
\end{equation}
which lie in $\oointerval{0}{1}$. In our notation, for any strike $K\ne F$, let $Y$ follow the inverse Gaussian distribution with mean $1$ and shape $|k|/2$. Then
\begin{equation}\label{eq:schadner}
\PP\left(\frac1Y\le\frac{v^2}{2|k|}\right)=\bar c_k(v) .
\end{equation}
Thus $v(k,c)^2/(2|k|)$ is the quantile at level $\bar c$ of $1/Y$. When the option price varies, the distribution is fixed and the quantile order varies; when the strike varies, the shape parameter of the distribution varies. Schadner refers to~\eqref{eq:schadner} as an explicit solution by treating the inverse Gaussian quantile function as known. By Theorem~\ref{thm:order} below, however, this quantile function admits no explicit formula.

The quantiles of the $\GIG$ family, and in particular its median, are also of independent interest. The mode and mean admit the formulas
\begin{equation}\label{eq:mean}
\text{mode}=\frac{p-1+\sqrt{(p-1)^2+ab}}a,\qquad
\EE[X]=\sqrt{\frac ba}\;\frac{K_{p+1}(\sqrt{ab})}{K_p(\sqrt{ab})} ,
\end{equation}
which are explicit in the sense of Definition~\ref{def:explicit} for fixed $p$. For the hyperbola distribution ($p=0$), symmetry gives the median $\sqrt{b/a}$. For the gamma distribution, it is often remarked that the median has no closed form (see, e.g.,~\cite{Lyon2023,Lyon2026}), although to our knowledge this had not previously been proved.

If $X\sim\GIG(p,a,b)$ and $s>0$, then $sX\sim\GIG(p,a/s,sb)$, so it suffices to study the case $a=b$. For $\alpha\in\oointerval{0}{1}$ and $\omega>0$, let $X_{p,\alpha}(\omega)$ denote the quantile of order $\alpha$ of $\GIG(p,\omega,\omega)$, that is, the unique $x>0$ satisfying $\PP(X\le x)=\alpha$. The quantile of order $\alpha$ of $\GIG(p,a,b)$ is then
\begin{equation}\label{eq:scale}
\sqrt{b/a}\;X_{p,\alpha}(\omega),\qquad \omega=\sqrt{ab} .
\end{equation}

\begin{mainresult}
\begin{theorem}[Quantiles of the generalized inverse Gaussian distribution]\label{thm:noformula}
Let $p\in\mathbb R$ and $\alpha\in\oointerval{0}{1}$ be fixed. For $a,b>0$, consider the quantile of order $\alpha$ of $\GIG(p,a,b)$, whose density is proportional to $x^{p-1}e^{-(ax+b/x)/2}$ on $\oointerval{0}{\infty}$; for $\alpha=\frac12$, this is the median.
\begin{enumerate}
\item[\textup{(i)}] If $p=0$ and $\alpha=\frac12$, the quantile equals $\sqrt{b/a}$.
\item[\textup{(ii)}] In all other cases, it is neither an explicit function of $a$ nor an explicit function of $b$, in the sense of Definition~\ref{def:explicit}, on any interval. Equivalently, the quantile $X_{p,\alpha}(\omega)$ of order $\alpha$ of $\GIG(p,\omega,\omega)$ is not an explicit function of $\omega$ on any interval.
\end{enumerate}
In particular, if $p\ne0$, the median of $\GIG(p,a,b)$ has no explicit formula.
\end{theorem}
\end{mainresult}

The two assertions in~(ii) are equivalent by~\eqref{eq:scale}: for fixed $b$, the relations $\omega=\sqrt{ab}$ and $a=\omega^2/b$ are algebraic. For the inverse Gaussian distribution $\IG(\mu,\lambda)$, the median is $\mu\,X_{-1/2,1/2}(\lambda/\mu)$, so likewise it is not an explicit function of either $\mu$ or $\lambda$.

Up to scale, the gamma distribution depends only on shape $p$, and a stronger obstruction holds.

\begin{mainresult}
\begin{theorem}[Quantiles of the gamma distribution]\label{thm:gamma}
Let $\alpha\in\oointerval{0}{1}$ be fixed. For $p>0$, let $x_\alpha(p)$ be the quantile of order $\alpha$ of the gamma distribution with shape $p$ and unit scale, whose density is $x^{p-1}e^{-x}/\Gamma(p)$ on $\oointerval{0}{\infty}$; for $\alpha=\frac12$, this is the median. Let $\mathcal B$ be the field of meromorphic functions on a connected open set $U\subset\mathbb C$ that contains $\cointerval{0}{\infty}$. On any interval, the function $p\mapsto x_\alpha(p)$ satisfies no algebraic differential equation with coefficients in $\mathcal B$, that is, no equation $P(x,x',\dots,x^{(n)})=0$ where $P$ is a nonzero polynomial with coefficients in $\mathcal B$. In particular, it is not explicit, in the sense of Definition~\ref{def:explicit}, on any interval, even if all functions of $\mathcal B$ are admitted as known functions of $p$.
\end{theorem}
\end{mainresult}

The field $\mathcal B$ contains the rational functions of $p$, the gamma function $\Gamma(p)$, its derivatives, and the Riemann zeta function. Hence no formula for the median of the gamma distribution can be built from $\Gamma(p)$ and the operations of Definition~\ref{def:explicit}. This does not contradict the approximations in the literature. By~\eqref{eq:chi} below, for small $p$,
\[
x_\alpha(p)=X+\frac{X^2}{p+1}+O(X^3),\qquad X=\big(\alpha\,\Gamma(1+p)\big)^{1/p},
\]
and each partial sum of this expansion is explicit once $\Gamma$ is admitted.

The same conclusion holds for the inverse gamma distribution by inversion, and for the $\chi^2$ distribution as a function of the degrees of freedom $2p$. At isolated values of $p$, the median $m_p=x_{1/2}(p)$ can have a simple expression, such as $m_1=\log2$ or $m_{1/2}=\frac12\Phi^{-1}(\frac34)^2$; Theorem~\ref{thm:gamma} rules out any such expression valid on an interval of $p$.

\subsection{A general theorem}\label{subsec:general}

The proofs do not depend on special properties of the generalized inverse Gaussian distribution. They apply to all densities of the form
\begin{equation}\label{eq:class}
f(x)=x^{p-1}e^{S(x)},
\end{equation}
up to a normalizing constant, where $S$ is a polynomial in $x$ and $1/x$. For $\GIG(p,a,b)$ we have $S(x)=-\frac12\big(ax+\frac bx\big)$. One may either fix the density and vary the quantile order, or fix the order and vary a parameter in the density.

\begin{mainresult}
\begin{theorem}[The order varies]\label{thm:order}
Let $I\subset\oointerval{0}{\infty}$ be an interval, bounded or not, let $p\in\mathbb R$, and let $S$ be a polynomial in $x$ and $1/x$ in which both a positive and a negative power of $x$ appear. Consider the probability distribution on $I$ whose density is proportional to $x^{p-1}e^{S(x)}$, and let $x_\alpha$ be its quantile of order $\alpha$. The quantile function $\alpha\mapsto x_\alpha$ is not explicit, in the sense of Definition~\ref{def:explicit}, on any subinterval of $\oointerval{0}{1}$.
\end{theorem}
\end{mainresult}

\begin{mainresult}
\begin{theorem}[A parameter varies]\label{thm:general}
Let $I$, $p$, and $S$ be as in Theorem~\ref{thm:order}, with $I$ and $p$ fixed, and suppose now that the coefficients of $S$ depend on a real parameter $\omega$ and are algebraic functions of $\omega$ (for example, polynomials). Let $\alpha\in\oointerval{0}{1}$ be fixed, and let $x_\alpha(\omega)$ be the quantile of order $\alpha$ of the distribution on $I$ whose density is proportional to $x^{p-1}e^{S(x)}$. If $\omega\mapsto x_\alpha(\omega)$ is explicit on some interval, then it is an algebraic function: it satisfies a nonzero polynomial equation whose coefficients are polynomials in $\omega$.
\end{theorem}
\end{mainresult}

By Theorem~\ref{thm:order}, for all $p\in\mathbb R$ and $a,b>0$, the quantile function of $\GIG(p,a,b)$ has no explicit formula in $\alpha$, even for the hyperbola distribution, whose median is explicit. Combined with~\eqref{eq:schadner}, this yields Theorem~\ref{thm:iv}(i). By Theorem~\ref{thm:general}, transcendental functions offer no help when a parameter varies: either the quantile is algebraic (as occurs by symmetry or scaling), or it admits no explicit formula at all. This yields Theorem~\ref{thm:noformula} and hence Theorem~\ref{thm:iv}(ii). Note also that the class~\eqref{eq:class} includes all powers $X^{1/n}$ ($n\ge1$) of $X\sim\GIG(p,a,b)$, as well as truncations of these distributions to fixed intervals.

The presence of a negative power of $x$ is necessary in both theorems. The exponential distribution has the explicit quantile function $-\log(1-\alpha)$, and the absolute value of a standard normal random variable has quantile function $\Phi^{-1}\big(\frac{1+\alpha}2\big)$. Similarly, $N(\omega,1)$ restricted to $\oointerval{0}{\infty}$ has density proportional to $e^{\omega x-x^2/2}$ and quantile $\omega-\Phi^{-1}\big((1-\alpha)\Phi(\omega)\big)$, which is explicit yet transcendental in $\omega$. When the order varies, the next theorem shows that these examples are typical. It covers all polynomials in $x$ and $1/x$.

\begin{mainresult}
\begin{theorem}[Complete classification when the order varies]\label{thm:class}
Let $I\subset\oointerval{0}{\infty}$ be an interval, bounded or not, let $p\in\mathbb R$, and let $S$ be any polynomial in $x$ and $1/x$. Let $x_\alpha$ be the quantile of order $\alpha$ of the distribution on $I$ whose density is proportional to $x^{p-1}e^{S(x)}$. The function $\alpha\mapsto x_\alpha$ is explicit on some subinterval of $\oointerval{0}{1}$ if and only if one of the following conditions holds:
\begin{enumerate}
\item[\textup{(i)}] the linear equation
\begin{equation}\label{eq:rational}
v'(x)+\left(\frac{p-1}x+S'(x)\right)v(x)=1
\end{equation}
has a solution $v$ that is a polynomial in $x$ and $1/x$;
\item[\textup{(ii)}] $p\ne0$ and $S(x)=Ax^{2p}+Bx^p+C$ with $A\ne0$;
\item[\textup{(iii)}] $p=0$ and $S$ is constant.
\end{enumerate}
In case~\textup{(i)}, $(\alpha+\alpha_0)\,x_\alpha'=v(x_\alpha)$ for some constant $\alpha_0$. In case~\textup{(ii)}, $x_\alpha^p$ is an affine function of $\Phi^{-1}(\beta_0+\beta_1\alpha)$, where $\beta_0$ and $\beta_1$ are constants. In case~\textup{(iii)}, $x_\alpha=e^{\beta_0+\beta_1\alpha}$.
\end{theorem}
\end{mainresult}

Condition~(i) is a finite computation: if $S$ contains powers of both signs, no such $v$ exists; if all exponents of $S$ are nonnegative and the largest one is $r\ge1$, then $v$ can exist only if $p$ is an integer and $p\ge r$ (Lemma~\ref{lem:rational}). The case of negative exponents reduces to this one by $x\mapsto1/x$. For the gamma distribution, the conclusion is as follows.

\begin{corollary}[Gamma and $\chi^2$ distributions, the order varies]\label{cor:chi2}
\leavevmode
\begin{enumerate}
\item[\textup{(i)}] The quantile function $\alpha\mapsto x_\alpha$ of the gamma distribution with shape $p>0$ is explicit on some interval if and only if $p=\frac12$ or $p$ is a positive integer.
\item[\textup{(ii)}] The quantile function of the $\chi^2$ distribution with $\nu\in\{1,2,3,\dots\}$ degrees of freedom is explicit on some interval if and only if $\nu=1$ or $\nu$ is even.
\item[\textup{(iii)}] Let $p>0$, and let $r\ge1$ be an integer. The quantile function of the distribution on $\oointerval{0}{\infty}$ with density proportional to $x^{p-1}e^{-x^r}$ is explicit on some interval if and only if $p/r=\frac12$ or $p/r$ is a positive integer.
\end{enumerate}
\end{corollary}

For shape $p=\frac12$, the formula is $x_\alpha=\frac12\,\Phi^{-1}\big(\frac{1+\alpha}2\big)^2$. For an integer $p\ge1$, $1-\alpha=e^{-x}\sum_{j<p}x^j/j!$ with $x=x_\alpha$, and the first-order equation is
\[
(1-\alpha)\,x^{p-1}x'=(p-1)!\sum_{j=0}^{p-1}\frac{x^j}{j!};
\]
for $p=2$, its solution is expressed with the Lambert $W$ function. By contrast, the quantile function of the $\chi^2$ distribution with three degrees of freedom has no explicit formula, and neither does that of the Maxwell distribution, whose density is proportional to $x^2e^{-x^2/2}$ (Figure~\ref{fig:chi2}).

\begin{figure}[!htb]
\centering
\includegraphics[width=.62\textwidth]{figures/fig_chi2.pdf}
\caption{Quantile functions of the $\chi^2$ distribution with $\nu=1,\dots,6$ degrees of freedom. The dashed orange curves have an explicit formula; the solid blue curves, for $\nu=3$ and $\nu=5$, have none (Corollary~\ref{cor:chi2}).}
\label{fig:chi2}
\end{figure}

\subsection{Summary of the results}\label{subsec:summary}

Table~\ref{tab:results} summarizes our nonexistence and classification results alongside the classical explicit cases. Explicit two-sided bounds and a circular contour integral representation for implied volatility and for the generalized inverse Gaussian median are treated in the companion preprint~\cite{Portier2026bounds}.

\begin{table}[!htb]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}p{6.9cm}@{}}
\toprule
Quantity & Variable & Explicit formula (Definition~\ref{def:explicit}) \\
\midrule[\heavyrulewidth]
\multicolumn{3}{@{}l}{\textbf{1. Black--Scholes implied volatility $v(k,c)$}} \\
\midrule
At the money ($K=F$) & price $c$ & \textbf{Yes:} $v=2\,\Phi^{-1}\big(\frac{1+c}2\big)$ (classical). \\
\addlinespace
Away from the money ($K\ne F$) & $C$, $K$, $F$, $S_0$, $r$ (or $T$ if $r\ne0$) & \textbf{No} (Theorem~\ref{thm:iv}, Corollary~\ref{cor:variables}), not even when $v(k',\cdot)$ is admitted for all $|k'|\ne|k|$ (Theorem~\ref{thm:strikes}). Minimal differential order is two (Corollary~\ref{cor:iv-order}). Non-$D$-finite by Gerhold~\cite{Gerhold2013}. \\
\midrule[\heavyrulewidth]
\multicolumn{3}{@{}l}{\textbf{2. Quantiles of $\GIG(p,a,b)$ and limiting cases}} \\
\midrule
Hyperbola ($p=0$) & $a$ or $b$, median ($\alpha=\frac12$) & \textbf{Yes:} $m=\sqrt{b/a}$ (by symmetry, Theorem~\ref{thm:noformula}(i)). \\
\addlinespace
$\GIG(p,a,b)$, any other $(p,\alpha)$ & $a$ or $b$ & \textbf{No} (Theorem~\ref{thm:noformula}(ii)). Includes the inverse Gaussian $\IG(\mu,\lambda)$ and reciprocal inverse Gaussian medians. \\
\addlinespace
$\GIG(p,a,b)$, any $(p,a,b)$ & order $\alpha$ & \textbf{No} (Theorem~\ref{thm:order}). \\
\addlinespace
Gamma, shape $p>0$ & shape $p$ & \textbf{No}, and no algebraic differential equation over meromorphic functions, even with $\Gamma(p)$ admitted (Theorem~\ref{thm:gamma}). \\
\addlinespace
Gamma, shape $p>0$ & order $\alpha$ & \textbf{Yes} if and only if $p=\frac12$ or $p\in\{1,2,3,\dots\}$ (Corollary~\ref{cor:chi2}(i)). \\
\addlinespace
$\chi^2_\nu$ ($\nu\ge1$) & order $\alpha$ & \textbf{Yes} if and only if $\nu=1$ or $\nu$ is even (Corollary~\ref{cor:chi2}(ii)). \\
\addlinespace
Density $x^{p-1}e^{S(x)}$, any Laurent polynomial $S$ & order $\alpha$ & Complete classification (Theorem~\ref{thm:class}). \\
\bottomrule
\end{tabular}
\caption{Overview of the nonexistence and classification results.}
\label{tab:results}
\end{table}

\subsection{Method of proof and plan of the paper}\label{subsec:how}

Figure~\ref{fig:structure} shows the logical dependencies of the proofs.

\begin{figure}[!htb]
\centering
\resizebox{\textwidth}{!}{% Proof dependencies (nonexistence).
\begin{tikzpicture}[
  font=\fontsize{8.3}{10.1}\selectfont,
  execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\thinmuskip=3mu\medmuskip=4mu\thickmuskip=5mu},
  box/.style={draw=black!50, rounded corners=3pt, align=center, inner sep=3.5pt, minimum height=10mm, text width=40mm},
  analytic/.style={box, fill=green!12!white},
  literature/.style={box, fill=black!13},
  result/.style={box, draw=black, very thick, fill=green!7!white},
  dependency/.style={-{Stealth[length=2mm]}, black!65, thick, rounded corners=3pt},
  heading/.style={font=\bfseries\fontsize{8.5}{10}\selectfont, text=black!65},
  panel/.style={draw=black!40, rounded corners=4pt, inner sep=6pt, fill=black!2}
]

\node[heading] at (0.0,2.71) {Tools (Sec.~\ref*{sec:tools})};
\node[heading] at (4.8,2.71) {Key steps};
\node[heading] at (9.6,2.71) {General statements};
\node[heading] at (14.4,2.71) {Results};
\node[analytic] (tools) at (0.00,-1.71) {\textbf{Removing the last function}\\
  of a formula\\
  Lemmas~\ref*{lem:steps} and~\ref*{lem:three}};
\node[analytic] (forms) at (4.80,1.71) {\textbf{Invariant forms}\\
  Two for each inversion\\
  Propositions~\ref*{prop:key-class} and~\ref*{prop:transfer}};
\node[analytic] (order) at (4.80,0.00) {\textbf{Order of the equation}\\
  Fixed density, the order varies\\
  Propositions~\ref*{prop:key-order} and~\ref*{prop:remove-order}};
\node[analytic] (param) at (4.80,-3.42) {\textbf{A parameter varies}\\
  Fixed order of the equation\\
  Propositions~\ref*{prop:key} and~\ref*{prop:remove}};
\node[analytic] (alg) at (4.80,-5.13) {\textbf{Algebraic quantiles}\\
  They are powers\\
  Proposition~\ref*{prop:algebraic}};
\node[result] (Tclass) at (9.60,1.71) {\textbf{Complete classification}\\
  The order varies, any $S$\\
  Theorems~\ref*{thm:class} and~\ref*{thm:relative}};
\node[result] (T15) at (9.60,0.00) {\textbf{Quantile functions}\\
  In the variable\\
  Theorem~\ref*{thm:order}};
\node[literature] (sch) at (9.60,-1.71) {\textbf{Implied volatility as a quantile}\\
  Bentata and Yor (2008);\\ Schadner (2026)};
\node[result] (T16) at (9.60,-3.42) {\textbf{A parameter varies}\\
  In the parameter\\
  Theorem~\ref*{thm:general}};
\node[literature] (hol) at (9.60,-6.84) {\textbf{Ostrowski (1946)}\\
  Independence of integrals};
\node[result] (Tstrikes) at (14.40,1.71) {\textbf{Implied volatility}\\
  One strike from the others\\
  Theorem~\ref*{thm:strikes}};
\node[result] (T11i) at (14.40,0.00) {\textbf{Implied volatility}\\
  The price varies\\
  Theorem~\ref*{thm:iv}(i)};
\node[result] (IVOrder) at (14.40,-1.62) {\textbf{Differential order}\\
  Minimal order two\\
  Corollary~\ref*{cor:iv-order}};
\node[result] (T11ii) at (14.40,-3.25) {\textbf{Implied volatility}\\
  Strike or forward price varies\\
  Theorem~\ref*{thm:iv}(ii), (iii)};
\node[result] (T13) at (14.40,-5.13) {\textbf{GIG distribution}\\
  No explicit median, $p\ne0$\\
  Theorem~\ref*{thm:noformula}};
\node[result] (T14) at (14.40,-6.84) {\textbf{Gamma distribution}\\
  No explicit median, even with $\Gamma$\\
  Theorem~\ref*{thm:gamma}};
\begin{scope}[on background layer]
  \node[panel, fit=(Tstrikes)(T11i)(IVOrder)(T11ii)(T13)(T14)] {};
  \draw[dependency] (tools.east) -- ++(0.4,0) |- (forms.west);
  \draw[dependency] (forms) -- (Tclass);
  \draw[dependency] (Tclass) -- (Tstrikes);
  \draw[dependency] (sch.east) -- ++(0.35,0) |- ($(Tstrikes.west)+(0,-0.25)$);
  \draw[dependency] (tools.east) -- ++(0.4,0) |- (order.west);
  \draw[dependency] (tools.east) -- ++(0.4,0) |- (param.west);
  \draw[dependency] (order) -- (T15);
  \draw[dependency] (T15) -- (T11i);
  \draw[dependency] (param) -- (T16);
  \draw[dependency] (sch.east) -- ++(0.35,0) |- ($(T11i.west)+(0,-0.25)$);
  \draw[dependency] (sch.east) -- ++(0.35,0) |- ($(T11ii.west)+(0,0.15)$);
  \draw[dependency] (T16.east) -- ($(T11ii.west)+(0,-0.15)$);
  \draw[dependency] (T16.east) -- ++(0.35,0) |- ($(T13.west)+(0,0.2)$);
  \draw[dependency] (alg.east) -- (T13.west);
  \draw[dependency] (T13) -- (T11ii);
  \draw[dependency] (T11i.south) -- (IVOrder.north);
  \draw[dependency] (T11ii.north) -- (IVOrder.south);
  \draw[dependency] (hol) -- (T14);
\end{scope}
\begin{scope}[shift={(-1.90,-7.35)}, every node/.style={font=\fontsize{8}{9.5}\selectfont, anchor=west}]
  \draw[draw=black, very thick, fill=green!7!white, rounded corners=1pt] (0,1.57) rectangle ++(0.28,0.24);
  \node at (0.4,1.69) {Result of the paper};
  \draw[draw=black!50, fill=green!12!white, rounded corners=1pt] (0,1.15) rectangle ++(0.28,0.24);
  \node at (0.4,1.27) {Analytical step};
  \draw[draw=black!50, fill=black!13, rounded corners=1pt] (0,0.73) rectangle ++(0.28,0.24);
  \node at (0.4,0.85) {Literature};
  \draw[dependency] (0,0.43) -- ++(0.56,0);
  \node at (0.65,0.43) {Used in the proof};
\end{scope}
\end{tikzpicture}}
\caption{Structure of the proofs. Each arrow points from a statement to a step or a result whose proof uses it.}
\label{fig:structure}
\end{figure}

The quantile function $x(\alpha)$ of a fixed density $f$ satisfies the differential equation $x'f(x)=1$. Suppose that $x$ is explicit, and consider the last function introduced to express it. If this final function appears nontrivially, then $x$ and its derivatives satisfy polynomial relations over the field generated by the preceding steps, and may therefore be viewed as functions on an algebraic curve. Comparing orders of zeros and poles in the differential equation shows that $x'$ has no pole anywhere on this curve. Because a function without poles on an algebraic curve lies in the base field, $x$ can be written without the final function. Peeling off the steps one after another reduces $x$ to an algebraic function, from which a final obstruction yields a contradiction. When a parameter of the density varies, the differential equation has higher order, but the elimination strategy is the same. When $S$ contains powers of only one sign, the comparison of orders no longer suffices, since explicit cases exist. It is replaced by two differential forms attached to each quantile function and invariant under the derivation. If one quantile function appears in a formula for another, the invariant forms of the two functions are linear combinations of each other with constant coefficients. This determines all explicit cases.

Section~\ref{sec:example} illustrates this argument on an elementary example using only rational functions. Section~\ref{sec:tools} develops the general differential-algebraic tools, and Section~\ref{sec:order} proves Theorem~\ref{thm:order} and Theorem~\ref{thm:iv}(i). Section~\ref{sec:class} proves Theorems~\ref{thm:class} and~\ref{thm:strikes} and Corollary~\ref{cor:chi2}. Section~\ref{sec:noformula} proves Theorem~\ref{thm:general}. Algebraic quantiles are classified in Section~\ref{sec:algebraic} via analytic continuation, completing the proofs of Theorem~\ref{thm:noformula} and Theorem~\ref{thm:iv}(ii) and~(iii). The gamma distribution requires a separate argument (Section~\ref{sec:gamma}). Near $p=0$, the quantile is a power series in $X=(\alpha\Gamma(1+p))^{1/p}$ whose coefficients are analytic in $p$. Its successive derivatives involve the integrals $\int_0^xs^{p-1}(\log s)^je^{-s}\dd s$, $j=0,1,2,\dots$, which are algebraically independent by a theorem of Ostrowski~\cite{Ostrowski1946}.

\emph{Scope.} When a parameter varies, Theorem~\ref{thm:general} requires powers of both signs in $S$. The beta and Student distributions, as functions of their shape parameters, are not of the form~\eqref{eq:class} and are not treated here.

\emph{Prerequisites.} To keep the paper self-contained, Appendix~\ref{app:algebra} reviews with examples the algebraic notions used in Sections~\ref{sec:tools}--\ref{sec:noformula} (fields, derivations, algebraic and transcendental functions, transcendence degree, algebraic curves, and Puiseux series), and Appendix~\ref{app:complex} does the same for complex analysis (analytic functions, poles, and analytic continuation).

\subsection{Related results}\label{subsec:known}

Gerhold~\cite{Gerhold2013} proved that implied volatility is not $D$-finite jointly in the underlying price, strike, and option price, meaning that it satisfies no complete system of linear differential equations with polynomial coefficients in these variables. Because quotients and compositions of $D$-finite functions need not be $D$-finite, this does not exclude all explicit expressions. The irreducibility of a differential equation means that its solutions cannot be expressed in terms of simpler functions. It was proved for the first Painlev\'e equation by Nishioka~\cite{Nishioka1988} and Umemura~\cite{Umemura1990}; Propositions~\ref{prop:key-order} and~\ref{prop:key} below are results of the same nature. For the Lambert $W$ function and related transcendental equations, see Rosenlicht~\cite{Rosenlicht1969} and Bronstein, Corless, Davenport, and Jeffrey~\cite{BronsteinEtAl2008}. Steinbrecher and Shaw~\cite{SteinbrecherShaw2008} studied the differential equations satisfied by quantiles as functions of their order. Differential forms invariant under a derivation were used by Ax~\cite{Ax1971} and Rosenlicht~\cite{Rosenlicht1976} to prove algebraic independence. For the second-order equations $x''=x'f(x)$ with $f$ rational, Freitag, Jaoui, Marker, and Nagloo~\cite{FreitagEtAl2023} gave a criterion of irreducibility (strong minimality), and classified the algebraic relations between the solutions when it holds. The equation of a quantile function is $x''=-(x')^2f'(x)/f(x)$. Section~\ref{sec:class} determines when its solutions are explicit and when a solution of one such equation is algebraic over solutions of others.

\subsection{Notation}\label{subsec:notation}

Table~\ref{tab:notation} collects the notation used across multiple sections; symbols used only locally are defined where they appear. The sign $\triangleq$ denotes equality by definition.

\begin{table}[!htb]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.5cm} >{\raggedright\arraybackslash}p{11.6cm}@{}}
\toprule
\multicolumn{2}{@{}l}{\textbf{Options}} \\
\midrule
$K,\ T,\ C$ & strike, maturity, and price of the call option \\
$F,\ r$ & forward price of the asset and interest rate to maturity $T$ \\
$\sigma$ & volatility of the asset \\
$k=\log(K/F)$ & log-strike (log-moneyness); $k=0$ corresponds to $K=F$ \\
$c=e^{rT}C/F$ & observed normalized price, in units of $e^{-rT}F$ \\
$v=v(k,c)=\sigma\sqrt T$ & total implied volatility: the unique $v>0$ solving $c_k(v)=c$ \\
$c_k(v)$ & Black--Scholes price~\eqref{eq:bs} at volatility $v$, in units of $e^{-rT}F$ \\
$c_{\min}=\max(0,1-e^k)$ & lower arbitrage bound for strike $k$ \\
$\bar c,\ \bar c_k(v)$ & relative prices~\eqref{eq:relative}, lying in $\oointerval{0}{1}$ \\
\midrule
\multicolumn{2}{@{}l}{\textbf{Probability}} \\
\midrule
$\PP,\ \EE$ & probability, expectation \\
$\Phi,\ \Phi^{-1}$ & standard normal distribution function and its inverse \\
$\GIG(p,a,b)$ & generalized inverse Gaussian distribution with density~\eqref{eq:density} \\
$\IG(\mu,\lambda)$ & inverse Gaussian distribution with mean $\mu$ and shape $\lambda$, i.e., $\GIG(-\frac12,\lambda/\mu^2,\lambda)$ \\
$x_\alpha$ & quantile of order $\alpha$: the unique number satisfying $\PP(X\le x_\alpha)=\alpha$ \\
$m$ & median (quantile of order $\frac12$) \\
$X_{p,\alpha}(\omega)$ & quantile of order $\alpha$ of $\GIG(p,\omega,\omega)$; usually $\omega=\sqrt{ab}$ \\
\midrule
\multicolumn{2}{@{}l}{\textbf{Algebra} (Sections~\ref{sec:tools}--\ref{sec:noformula} and Appendix~\ref{app:algebra})} \\
\midrule
$\omega,\ D$ & independent variable and derivation $\mathrm d/\mathrm d\omega$ \\
$\KK,\ \LL,\ \KK_0\subset\KK_1\subset\cdots$ & fields of functions; $\KK_i$ contains the functions obtained in the first $i$ steps of a formula \\
$\overline{\KK}$ & algebraic closure of $\KK$ (field of functions algebraic over $\KK$) \\
$\ord$ & order of a function at a place: positive at a zero, negative at a pole \\
\bottomrule
\end{tabular}
\caption{Notation.}
\label{tab:notation}
\end{table}

\section{The Idea of the Proof on an Example}\label{sec:example}

We take the simplest distribution of the family, $\GIG(0,1,1)$, whose density is
\[
f(x)=\frac{e^{-(x+1/x)/2}}{Z\,x},\qquad x>0 .
\]
Let $x(\alpha)$ be its quantile function. We show that $x(\alpha)$ is not a rational function of $e^\alpha$. Although this rules out only a small class of formulas, the proof of the general theorem follows the exact same blueprint.

\emph{The differential equation.} By definition, $\int_0^{x(\alpha)}f(s)\dd s=\alpha$. Differentiating with respect to $\alpha$ and setting $y=x'$ gives $y\,f(x)=1$. Taking the logarithmic derivative eliminates the normalizing constant $Z$:
\begin{equation}\label{eq:example}
\frac{y'}y=-\ell(x)\,y,\qquad y=x',\qquad \ell(x)\triangleq\frac{f'(x)}{f(x)}=-\frac1x-\frac12+\frac1{2x^2} .
\end{equation}

\emph{A change of variable.} Suppose that $x$ is a rational function of $t=e^\alpha$. Then so are $y$ and $y'$, because
\[
\frac{\mathrm d}{\mathrm d\alpha}=t\,\frac{\mathrm d}{\mathrm dt} .
\]
We now allow $t$ to range over all complex values, including $t=\infty$. Near a point $t_0$, any nonzero rational function behaves like $a\,(t-t_0)^\nu$ for some constant $a\ne0$ and integer $\nu$, which we call its \emph{exponent} at $t_0$; it is negative at a pole and positive at a zero. At $t=\infty$ we expand in powers of $1/t$ instead of $t-t_0$. Exponents add under multiplication.

\emph{Effect of the derivation on exponents.} Let $g$ have exponent $\nu\ne0$ at $t_0$. If $t_0\ne0,\infty$, then $g'=t\,\mathrm dg/\mathrm dt$ behaves like $a\nu t_0(t-t_0)^{\nu-1}$, so its exponent drops by $1$. If $t_0=0$, then $g'$ behaves like $a\nu t^\nu$, leaving the exponent unchanged; the same holds at $t_0=\infty$. Consequently, $g'/g$ has exponent at least $-1$ everywhere, and at least $0$ at $t_0=0$ and $t_0=\infty$.

\emph{At $t_0\ne0,\infty$, $x$ has neither a pole nor a zero.} Suppose that $x$ has a pole of exponent $-i$ ($i\ge1$). Then $y$ has exponent $-i-1$ and $\ell(x)\to-\frac12$, so the right-hand side of~\eqref{eq:example} has exponent $-i-1<-1$, whereas the left-hand side has exponent at least $-1$, a contradiction. Suppose instead that $x$ has a zero of exponent $i\ge1$. Then $\ell(x)$ behaves like $1/(2x^2)$, of exponent $-2i$, while $y$ has exponent $i-1$. The right-hand side again has exponent $-i-1<-1$, giving the same contradiction. Hence $x$ takes a finite nonzero value at $t_0$, and neither $x$ nor $y$ has a pole there.

\emph{At $t_0=0$ and $t_0=\infty$, $y$ has no pole.} If $x$ has no pole, this is immediate. If $x$ has a pole, then $\ell(x)\to-\frac12$; since $y'/y$ has no pole, \eqref{eq:example} shows that $y$ has no pole either.

\emph{Conclusion.} Thus $y$ is a rational function of $t$ with no poles anywhere, not even at $\infty$, and must therefore be constant. Then $y'=0$, and~\eqref{eq:example} yields $\ell(x)=0$ since $y\ne0$. Hence $x$ satisfies a polynomial equation with constant coefficients and is constant as well. Because a quantile function cannot be constant, this contradiction proves the claim. \qed

\medskip
The function $e^\alpha$ entered only through how differentiation shifts exponents. If $e^\alpha$ is replaced by $\log\alpha$, the Lambert function, or any solution of a first-order equation, only that local rule changes. In the general setting:
\begin{itemize}
\item the complex constants are replaced by all functions obtained in earlier steps of the formula, and $e^\alpha$ by the final function;
\item the Riemann sphere on which $t$ moves is replaced by an algebraic curve, because the final function may satisfy a polynomial relation with its derivative;
\item the conclusion ``$x$ is constant'' becomes ``$x$ can be expressed without the final function,'' allowing us to strip off the remaining steps one by one.
\end{itemize}
The negative power of $x$ in the density is essential: it drives the contradiction at zeros of $x$. By contrast, for the exponential distribution $\ell(x)=-1$, a simple zero produces no contradiction, and indeed the quantile function $-\log(1-\alpha)$ is explicit.

\section{The Tools}\label{sec:tools}

This section develops the ingredients shared by the proofs of Theorems~\ref{thm:order} and~\ref{thm:general}: the differential-field formulation of explicit functions, valuation orders on algebraic curves, and the elimination of the final step in a tower. The independent variable is denoted by $\omega$, with derivation $D=\mathrm d/\mathrm d\omega$; in applications, $\omega$ stands for the price $c$, the strike $k$, quantile order $\alpha$, or gamma shape $p$.

\subsection{Explicit functions}\label{subsec:tower}

A \emph{field} is a set closed under addition, subtraction, multiplication, and division by nonzero elements. A \emph{differential field} is additionally equipped with a derivation, that is, an additive map $D$ satisfying $D(xy)=xDy+yDx$. The basic example is the field $\mathbb C(\omega)$ of rational functions of $\omega$; another is $\mathbb C(\omega,e^\omega)$, the field of rational functions of $\omega$ and $e^\omega$. Throughout this paper, all fields contain $\mathbb C$. A function is \emph{algebraic} over a field $\KK$ if it is a root of a nonzero polynomial with coefficients in $\KK$ (such as $\sqrt\omega$ over $\mathbb C(\omega)$), and \emph{transcendental} otherwise (such as $e^\omega$ over $\mathbb C(\omega)$). We denote by $\overline \KK$ the field of all functions algebraic over $\KK$. The derivation of $\KK$ extends uniquely to $\overline \KK$ (Appendix~\ref{app:alg}). The field $\KK$ is \emph{algebraically closed} if $\KK=\overline \KK$. The \emph{transcendence degree} of $\LL$ over $\KK$ is the maximum number of algebraically independent transcendental functions in $\LL$ over $\KK$ (Appendix~\ref{app:degree}); it is $0$ precisely when every element of $\LL$ is algebraic over $\KK$.

A function is \emph{explicit} on an interval if it coincides on some subinterval with an element of the last field of a chain $\mathbb C(\omega)=\KK_0\subset \KK_1\subset\dots\subset \KK_n$ of differential fields of meromorphic functions, where each $\KK_{i+1}$ is generated over $\KK_i$ by
\begin{enumerate}
\item[(a)] a function algebraic over $\KK_i$; or
\item[(b)] $\theta$ and $\theta'$, where $A(\theta,\theta')=0$ for some nonzero polynomial $A$ in two variables with coefficients in $\KK_i$; or
\item[(c)] $y,y',\dots,y^{(n-1)}$, where $y$ is a solution of a linear differential equation of order $n$ with coefficients in $\KK_i$; or
\item[(d)] $\theta=\Phi^{-1}(f)$ and $\xi=e^{\theta^2/2}$, where $f\in \KK_i$.
\end{enumerate}
The functions are complex-valued, and $\Phi^{-1}$ denotes any analytic branch of the inverse of the entire function $\Phi$. This formalizes Definition~\ref{def:explicit}: the chain records the steps of a formula, and $\KK_i$ consists of all functions obtainable in the first $i$ steps. Steps~(a), (b), and~(c) correspond to types~1, 2, and~3, while~(d) accounts for the inverse normal function in type~4. For instance, $e^{\sqrt\omega}$ corresponds to the chain $\mathbb C(\omega)\subset\mathbb C(\omega,\sqrt\omega)\subset\mathbb C(\omega,\sqrt\omega,e^{\sqrt\omega})$. To prove that a function is not explicit, we show that it can never appear for the first time at any step of any such chain.

Let us verify that all functions listed after Definition~\ref{def:explicit} arise in this way. Let $f\in \KK_i$. Step~(b) yields $e^f$, $\log f$, and antiderivatives of $f$, whose derivatives are $f'e^f$, $f'/f$, and $f$. It also yields the Lambert function $W(f)$, since $\theta e^\theta=f$ implies $f\,\theta'(1+\theta)=f'\theta$. Two steps of type~(b) yield $\Phi(f)$, whose derivative is $f'e^{-f^2/2}/\sqrt{2\pi}$. Step~(c) yields $K_\nu(f)$ and generalized hypergeometric functions of $f$ with constant parameters. In~(c) the linear equation may be assumed homogeneous: if its right-hand side is $h\ne0$, dividing by $h$ and differentiating eliminates it.

\subsection{Functions on a curve}\label{subsec:vocabulary}

In Section~\ref{sec:example}, the functions were rational functions of one variable $t$ examined at every point of the sphere. When the final function $\theta$ of a formula satisfies a polynomial relation with its derivative $\theta'$, we consider rational functions of $\theta$ and $\theta'$, that is, functions on the algebraic curve defined by this equation. The method remains the same. Appendix~\ref{app:curves} illustrates the following facts through examples; for proofs we refer to Stichtenoth~\cite{Stichtenoth2009}.

Let $\KK$ be an algebraically closed field, and let $\LL$ be a field generated over $\KK$ by finitely many elements, any two of which satisfy a polynomial relation over $\KK$. If $\LL\ne \KK$, then $\LL$ is the function field of an algebraic curve over $\KK$. The points of the curve (more precisely, its \emph{places}) play the role of points of the sphere. At each place there is a local parameter $\zeta$, analogous to $t-t_0$, and every nonzero element of $\LL$ expands as a Laurent series
\[
\sum_{n\ge\nu}a_n\zeta^n,\qquad a_n\in \KK,\quad a_\nu\ne0 .
\]
The integer $\nu$, called the exponent in Section~\ref{sec:example}, is the \emph{order} of the element, denoted by $\ord$; it is positive at a zero and negative at a pole. We rely on one fundamental fact:

\medskip
\noindent$(\ast)$ \emph{Every element of $\LL\setminus\KK$ has at least one zero and at least one pole.}
\medskip

In particular, an element with no poles must lie in $\KK$, generalizing the fact that a rational function without poles on the Riemann sphere is constant.

Suppose now that $\KK$ and $\LL$ carry a derivation $D$ with $D(\KK)\subset \KK$. Termwise differentiation gives
\begin{equation}\label{eq:Dseries}
D\left(\sum a_n\zeta^n\right)=\sum D(a_n)\,\zeta^n+\left(\sum n\,a_n\zeta^{n-1}\right)D\zeta .
\end{equation}
The first sum differentiates the coefficients (which need not be constants), and the second differentiates the powers of $\zeta$. Denote by $\delta$ the order of $D\zeta$. Then for every nonzero $z\in\LL$,
\begin{equation}\label{eq:orders}
\ord Dz\ge\ord z+\min(0,\delta-1),\qquad\text{and}\qquad \ord Dz=\ord z+\delta-1\ \text{ if $\delta\le0$ and $\ord z\ne0$.}
\end{equation}
In Section~\ref{sec:example}, $\zeta=t-t_0$ and $D\zeta=t$, so $\delta=0$ for $t_0\ne0,\infty$ and differentiation lowers orders by $1$, whereas at $t_0=0$ we have $\delta=1$ and differentiation does not lower orders. To verify~\eqref{eq:Dseries}, observe that the right-hand side defines a derivation on Laurent series that agrees with $D$ on $\KK(\zeta)$, and $\LL$ is algebraic over $\KK(\zeta)$.

\subsection{Removing the last function}\label{subsec:remove}

Let $x=x(\omega)$ satisfy a differential equation, and suppose that this equation enjoys the following descent property:
\begin{enumerate}
\item[(P)] \emph{if $\KK$ is an algebraically closed differential field containing $\overline{\KK_0}$, and if the solution $x$ and all its derivatives are algebraic over an extension of $\KK$ of transcendence degree at most $1$, then $x\in \KK$.}
\end{enumerate}
In words, whenever a solution can be expressed using a single new transcendental function, it can already be expressed without it. Propositions~\ref{prop:key-order} and~\ref{prop:key} below establish property~(P) for our quantile equations.

\begin{lemma}\label{lem:steps}
Let $\KK_i\subset \KK_{i+1}$ be as in one of the steps \textup{(a)}, \textup{(b)}, \textup{(c)}, and let $x$ be a solution of an equation satisfying \textup{(P)}. If $x$ is algebraic over $\KK_{i+1}$, then $x$ is algebraic over $\KK_i$.
\end{lemma}

\begin{proof}
For~(a) the claim is immediate. For~(b), the field $\KK_{i+1}=\KK_i(\theta,\theta')$ has transcendence degree at most $1$ over $\KK_i$, and all derivatives of $x$ are algebraic over $\KK_{i+1}$ as well; property~(P) with $\KK=\overline{\KK_i}$ gives $x\in\overline{\KK_i}$.

\emph{Step} \textup{(c)}. We reduce this case to steps of type~(b) adjoining only constants. The idea is variation of constants: once a fundamental matrix of solutions of a linear equation is known, any solution is a constant linear combination of its columns. Let $\LL=\KK_i(y,\dots,y^{(n-1)})$ and $\mathsf Y=(y,\dots,y^{(n-1)})^{\mathsf T}$, so that $D\mathsf Y=\mathsf A\mathsf Y$ for a matrix $\mathsf A$ with entries in $\KK_i$. Introduce a matrix $Z=(Z_{jl})$ of $n^2$ new variables algebraically independent over $\LL$, and extend $D$ to $\LL(Z)$ by $DZ=\mathsf AZ$. Then $\MM=\KK_i(Z)$ is a differential field, and the vector $\mathsf C=Z^{-1}\mathsf Y$ satisfies
\[
D\mathsf C=-Z^{-1}(DZ)Z^{-1}\mathsf Y+Z^{-1}\mathsf A\mathsf Y=0 .
\]
Thus $\LL(Z)=\MM(\mathsf C_1,\dots,\mathsf C_n)$ is obtained from $\MM$ by $n$ steps of type~(b) with equation $\theta'=0$. Since $x$ is algebraic over $\LL(Z)$, applying case~(b) $n$ times shows that $x$ is algebraic over $\MM$. Hence $x$ is algebraic over both $\LL$ and $\MM$. Because $\LL$ and $\MM$ are algebraically independent over $\KK_i$, $x$ must be algebraic over $\KK_i$: otherwise the transcendence degree of $\LL(Z)$ over $\KK_i$ would be at most $1+(\operatorname{tr}\LL-1)+(\operatorname{tr}\MM-1)$ (where $\operatorname{tr}$ denotes transcendence degree over $\KK_i$) rather than $\operatorname{tr}\LL+\operatorname{tr}\MM$.
\end{proof}

\subsection{The inverse of the normal distribution function}\label{subsec:stepd}

Because $\Phi^{-1}$ satisfies a nonlinear second-order differential equation, step~(d) cannot be reduced to transcendence degree one and requires a separate analysis. Set $\KK=\overline{\KK_i}$. Differentiating $\Phi(\theta)=f$, where $\theta=\Phi^{-1}(f)$ and $f\in\KK_i$, gives
\begin{equation}\label{eq:quantile-step}
D\theta=g\xi,\qquad D\xi=g\,\theta\, \xi^2,\qquad g=\sqrt{2\pi}\,Df\in \KK .
\end{equation}
If $\theta$ and $\xi$ satisfy a polynomial relation over $\KK$, then $\KK(\theta,\xi)$ has transcendence degree at most $1$ over $\KK$ and property~(P) already applies. We therefore assume that $\theta$ and $\xi$ are algebraically independent over $\KK$; in particular, $g\ne0$. Let $\FF$ be the algebraic closure of $\KK(\theta)$, endowed with the derivation $\partial=\partial/\partial\theta$ vanishing on $\KK$; the elements $a\in \FF$ with $\partial a=0$ are precisely those of $\KK$. Any function $x$ algebraic over $\KK(\theta,\xi)$ expands as a Puiseux series in decreasing powers of $\xi$, with coefficients in $\FF$ and exponents in $\frac1e\mathbb Z$ for some integer $e\ge1$ (Appendix~\ref{app:puiseux}). The \emph{degree} of such a series is its largest exponent. By~\eqref{eq:quantile-step}, for $a\in \FF$ and $\rho\in\mathbb Q$,
\begin{equation}\label{eq:lead}
D(a\xi^\rho)=g\,(D_\rho a)\,\xi^{\rho+1}+a^*\xi^\rho,\qquad D_\rho a=\partial a+\rho\,\theta a,
\end{equation}
where $a^*\in \FF$ is obtained by applying $D$ to the coefficients of $a$ in $\KK$. In particular, $D$ raises the degree by at most $1$. The next lemma records three properties of $D_\rho$; in its proof, orders at a place of $\FF$ over a finite value $\theta=\theta_0$ are normalized so that $\theta-\theta_0$ has order $1$ (and may therefore be rational).

\begin{lemma}\label{lem:three}
Let $a\in \FF$, $a\ne0$.
\begin{enumerate}
\item[\textup{(1)}] If $D_\rho a=0$, then $\rho=0$ and $a\in \KK$.
\item[\textup{(2)}] $D_{-1}a$ is not a nonzero element of $\KK$.
\item[\textup{(3)}] Let $S$ be a polynomial in $x$ and $1/x$ with coefficients in $\KK$ in which both a positive and a negative power of $x$ appear, and let $p\in\mathbb R$. If $a\notin \KK$, put $w=\partial(S(a))+(p-1)\,\partial a/a$, $y_1=\partial a$, and $y_{j+1}=(\partial+j\theta+w)\,y_j$ for $j\ge1$. Then $y_j\ne0$ for all $j\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}

(1) As $\theta\to\infty$, $a$ behaves like a power of $\theta$, so $\partial a/a=O(1/\theta)$. If $\partial a/a=-\rho\,\theta$, then $\rho=0$ and $\partial a=0$.

(2) Suppose that $\partial a-\theta a=\kappa\in \KK$ with $\kappa\ne0$. If $a$ had a pole of order $\nu$ over a finite value of $\theta$, then $\partial a$ would have a pole of order $\nu+1$ while $\theta a$ would have a pole of order at most $\nu$; thus $a$ has no such pole. The average of the conjugates of $a$ over $\KK(\theta)$ satisfies the same equation and is a polynomial in $\theta$, nonzero since $\kappa\ne0$. The degree of $\theta a$ then exceeds those of $\partial a$ and $\kappa$, which is impossible.

(3) We have $y_1=\partial a\ne0$. Suppose that $y_j\ne0$ and $y_{j+1}=0$ for some $j\ge1$, that is,
\begin{equation}\label{eq:yj}
\frac{\partial y_j}{y_j}+(p-1)\,\frac{\partial a}a=-\partial Q,\qquad Q=S(a)+\frac{j\,\theta^2}2 .
\end{equation}
Over any finite value of $\theta$, the left-hand side has a pole of order at most $1$, and as $\theta\to\infty$ it is $O(1/\theta)$. If $Q$ had a pole, then $\partial Q$ would either have a pole of order greater than $1$ over a finite value of $\theta$, or satisfy $\theta\,\partial Q\not=O(1)$ as $\theta\to\infty$. Hence $Q$ has no poles, so $Q\in \KK$; this implies $w=-j\theta+(p-1)\,\partial a/a$ and $\partial y_j/y_j=-(p-1)\,\partial a/a$.
\begin{itemize}
\item If $j\ge2$, put $z=y_{j-1}/y_j$. Since $y_j=(\partial-\theta+(p-1)\,\partial a/a)\,y_{j-1}$, we obtain $\partial z=1+\theta z$, that is, $D_{-1}z=1$, contradicting~(2).
\item If $j=1$, put $z=\partial a/a$. Then $\partial z/z=-p\,z$. Since $S(a)$ is a quadratic polynomial in $\theta$, $a$ has neither zeros nor poles over finite values of $\theta$, so $z$ has at most a pole of order strictly less than $1$ there. If $z$ had a zero or a pole over a finite value of $\theta$, then $\partial z/z$ would have a pole of order exactly $1$, whereas $-p\,z$ could not. Thus $z$ has neither zeros nor poles over finite values of $\theta$. As $\theta\to\infty$, either $a$ or $1/a$ grows like a power of $\theta$, so $z$ has a zero at $\infty$. Hence $z$ has a zero and no pole, contradicting~$(\ast)$.\qedhere
\end{itemize}
\end{proof}

\section{A Fixed Density: the Order Varies}\label{sec:order}

In this section, the density $f(x)=x^{p-1}e^{S(x)}$ of~\eqref{eq:class} is fixed and the independent variable is quantile order $\alpha$. We prove Theorem~\ref{thm:order} and deduce Theorem~\ref{thm:iv}(i) by carrying out the strategy of Section~\ref{sec:example} in full generality.

\subsection{The differential equation}\label{subsec:order}

Let $D=\mathrm d/\mathrm d\alpha$, $x=x_\alpha$, and $y=Dx$. By the definition of the quantile, $y\,f(x)$ is a nonzero constant. Taking the logarithmic derivative gives
\begin{equation}\label{eq:order-ode}
\frac{Dy}y=-\ell(x)\,y,\qquad \ell(x)\triangleq\frac{f'(x)}{f(x)}=\frac{p-1}x+S'(x).
\end{equation}
The coefficients of $\ell$ are constants. Let $r\ge1$ and $-q\le-1$ be the highest and lowest exponents appearing in $S$. By~\eqref{eq:order-ode}, all higher derivatives of $x$ are rational functions of $x$ and $y$.

\subsection{The key proposition}

To eliminate steps~(a)--(c) of an explicit tower via Lemma~\ref{lem:steps}, we first verify property~(P) for the quantile equation~\eqref{eq:order-ode}. The argument mirrors Section~\ref{sec:example} on the algebraic curve generated by $x$ and $y=Dx$: because $S$ contains both positive and negative powers of $x$, any pole or zero of $x$ forces a pole of $\ell(x)y$ too strong to be matched by $Dy/y$.

\begin{proposition}\label{prop:key-order}
Let $\KK$ be an algebraically closed differential field, and let $x\ne0$, $y=Dx\ne0$ satisfy~\eqref{eq:order-ode}. If $x$ and $y$ are algebraic over an extension of $\KK$ of transcendence degree at most $1$, then $x\in \KK$.
\end{proposition}

\begin{proof}
Suppose that $x\notin \KK$. By~\eqref{eq:order-ode}, $\LL=\KK(x,y)$ is a differential field, and Section~\ref{subsec:vocabulary} applies. We show that $y$ has no pole. Fix a place of $\LL$, and put $\delta=\ord D\zeta$.

\emph{Places where $x=\infty$ or $x=0$.} Let $-\mu$ be the order of $S(x)$, with $\mu\ge1$; then $\ell(x)$ has order $-\mu-\ord x$. If $\delta\le0$, then $\ord y=\ord x+\delta-1$ by~\eqref{eq:orders}, so the right-hand side of~\eqref{eq:order-ode} has order $-\mu+\delta-1$, whereas $Dy/y$ has order at least $\delta-1$, a contradiction. Thus $\delta\ge1$, and $Dy/y$ has no pole by~\eqref{eq:orders}. Hence $\ell(x)\,y$ has no pole either, giving $\ord y\ge\mu+\ord x$. This bound is nonnegative: trivially so if $x=0$, and if $x=\infty$ then $\mu=-r\ord x\ge-\ord x$.

\emph{Other places.} Here $x$ takes a value $x_0\in \KK\setminus\{0\}$, so $\ell(x)$ has no pole. Suppose that $y$ has a pole of order $\rho\ge1$, and let $i\ge1$ be the order of $x-x_0$. Since $D(x-x_0)=y-Dx_0$ has order $-\rho$, \eqref{eq:orders} implies $\delta\le0$ and $1-\delta=i+\rho$. Hence $Dy/y$ has order $-(i+\rho)$, while $\ell(x)\,y$ has order at least $-\rho$, a contradiction.

Therefore $y\in \KK$ by~$(\ast)$, whence $\ell(x)=-Dy/y^2\in\KK$. Because $\ell$ is a nonconstant rational function, $x$ is algebraic over $\KK$, so $x\in \KK$, a contradiction.
\end{proof}

Thus equation~\eqref{eq:order-ode} satisfies property~(P) of Section~\ref{subsec:remove}.

\subsection{Removing the inverse of the normal distribution function}

Lemma~\ref{lem:steps} now eliminates steps~(a)--(c), leaving only step~(d), where adjoining $\theta=\Phi^{-1}(f)$ and $\xi=e^{\theta^2/2}$ raises the transcendence degree by up to two. Expanding a putative algebraic solution $x$ in decreasing powers of $\xi$ reduces this step to the differential operator $D_\rho$ analyzed in Lemma~\ref{lem:three}, proving that neither $\xi$ nor $\theta$ can enter $x$.

\begin{proposition}\label{prop:remove-order}
Let $\KK_i\subset \KK_{i+1}$ be as in one of the steps \textup{(a)--(d)}. If the quantile function $x$ is algebraic over $\KK_{i+1}$, then it is algebraic over $\KK_i$.
\end{proposition}

\begin{proof}
For steps~(a), (b), and~(c), this follows from Lemma~\ref{lem:steps}. For step~(d) we adopt the notation of Section~\ref{subsec:stepd}: $\KK=\overline{\KK_i}$, $\theta$ and $\xi$ satisfy~\eqref{eq:quantile-step} and may be assumed algebraically independent over $\KK$, $\FF$ is the algebraic closure of $\KK(\theta)$, and $x$ is a Puiseux series in decreasing powers of $\xi$ with coefficients in $\FF$. References~(1), (2), and~(3) below point to Lemma~\ref{lem:three}.

\emph{The series $x$ has degree $0$.} Otherwise $S(x)$ has degree $\mu>0$, and $D(S(x))$ has degree $\mu+1$ by~\eqref{eq:lead} and~(1). Since $\ell(x)\,y=D(S(x))+(p-1)\,Dx/x$ while both $Dx/x$ and $Dy/y$ have degree at most $1$, \eqref{eq:order-ode} cannot hold.

Hence $x=a+\cdots$ with $a\in \FF\setminus\{0\}$.

\emph{We have $a\in \KK$.} Suppose that $a\notin \KK$. Then $y=g\,(\partial a)\xi+\cdots$ with $\partial a\ne0$, and equating coefficients of $\xi$ in~\eqref{eq:order-ode} via~\eqref{eq:lead} yields
\[
\frac{\partial(\partial a)}{\partial a}+\theta=-\ell(a)\,\partial a,\qquad\text{that is,}\qquad \frac{\partial(\partial a)}{\partial a}+(p-1)\,\frac{\partial a}a=-\partial\left(S(a)+\frac{\theta^2}2\right).
\]
In the notation of~(3), this reads $y_2=(\partial+\theta+w)\,\partial a=0$, which is impossible.

\emph{We have $x=a$.} Suppose instead that $x=a+b\xi^{-\rho}+\cdots$ with $\rho>0$ and $b\in \FF\setminus\{0\}$. By~\eqref{eq:lead},
\[
y=Da+g\,(D_{-\rho}b)\,\xi^{1-\rho}+\cdots,\qquad
Dy=D^2a+g^2\,(D_{1-\rho}D_{-\rho}b)\,\xi^{2-\rho}+\cdots,
\]
where $Da,D^2a\in\KK$ and omitted terms have lower degree in $\xi$. Compare coefficients of $\xi^{2-\rho}$ in $Dy=-\ell(x)\,y^2$. On the right-hand side, $\ell(x)=\ell(a)+O(\xi^{-\rho})$, so $-\ell(x)\,y^2$ equals $-\ell(a)(Da)^2\in \KK$ plus terms of degree at most $\max(1-\rho,2-2\rho)<2-\rho$. Consequently, $g^2D_{1-\rho}D_{-\rho}b$ vanishes if $\rho\ne2$ and lies in $\KK$ if $\rho=2$. By~(1), $D_{-\rho}b\ne0$. If $\rho\ne1$, then $D_{1-\rho}D_{-\rho}b\ne0$ by~(1) again; moreover, when $\rho=2$ this expression is $D_{-1}$ applied to an element of $\FF$ and thus cannot lie in $\KK$ by~(2). If $\rho=1$, then $D_{-1}b\notin \KK$ by~(2), whence $D_0D_{-1}b=\partial(D_{-1}b)\ne0$. Every case yields a contradiction, so $x=a\in \KK$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:order} and of Theorem~\ref{thm:iv}, part (i)}\label{subsec:proof-iv1}

\emph{Proof of Theorem~\ref{thm:order}.} If $x$ is explicit on some interval, applying Proposition~\ref{prop:remove-order} inductively down the chain shows that $x$ is algebraic over $\KK_0=\mathbb C(\alpha)$. Applying Proposition~\ref{prop:key-order} once more with $\KK=\mathbb C$ (since $\mathbb C(\alpha)$ has transcendence degree $1$ over $\mathbb C$) gives $x\in\mathbb C$. This contradicts the fact that a quantile function is nonconstant. \qed

\medskip
\emph{Implied volatility and quantiles.} We now verify~\eqref{eq:schadner} for every $k\ne0$. Assume first that $k>0$, so $\bar c_k=c_k$. Putting $u=k/2$ and $z=v^2/4$ gives $-\frac kv\pm\frac v2=\frac{\pm z-u}{\sqrt z}$, and~\eqref{eq:bs} becomes
\begin{equation}\label{eq:bs-ig}
c_k(v)=\Phi\left(\frac{z-u}{\sqrt z}\right)-e^{2u}\,\Phi\left(-\frac{z+u}{\sqrt z}\right).
\end{equation}
If $X\sim\IG(\mu,\lambda)$ with $\lambda/\mu=u$, then the right-hand side is the distribution function of $Z=\lambda/X$ (Shuster~\cite{Shuster1968}; see also~\cite{FolksChhikara1978}): it tends to $0$ as $z\to0^+$ and its derivative with respect to $z$ is the density of $\GIG(\frac12,1,u^2)$. Since $Z/u$ and $1/Y$ both follow $\GIG(\frac12,u,u)$, this proves~\eqref{eq:schadner}.

Now let $k<0$. Since $\Phi(-t)=1-\Phi(t)$, \eqref{eq:bs} gives $1-c_k(v)=e^k\,\big(1-c_{-k}(v)\big)$. Here $c_{\min}=1-e^k$, so
\begin{equation}\label{eq:parity}
\bar c_k(v)=1-e^{-k}\big(1-c_k(v)\big)=c_{-k}(v),\qquad v>0 .
\end{equation}
Thus the relative price is invariant under $k\mapsto -k$, and~\eqref{eq:schadner} for $k<0$ reduces to the case $-k>0$. Combining~\eqref{eq:schadner} with~\eqref{eq:scale} yields, for all $k\ne0$,
\begin{equation}\label{eq:iv-X}
\frac{v(k,c)^2}{2|k|}=X_{1/2,\bar c}\left(\frac{|k|}2\right).
\end{equation}

\emph{Proof of Theorem~\ref{thm:iv}, part} (i). Fix $k\ne0$. By~\eqref{eq:iv-X}, $\bar c\mapsto v(k,c)^2/(2|k|)$ is the quantile function of $\GIG(\frac12,\frac{|k|}2,\frac{|k|}2)$, whose density has the form~\eqref{eq:class} with constant coefficients. By Theorem~\ref{thm:order}, it is not explicit on any interval. Since~\eqref{eq:relative} expresses $\bar c$ as an affine function of $c$ with constant coefficients, $c\mapsto v(k,c)$ is not explicit on any interval either. \qed

\section{The Order Varies: Complete Classification}\label{sec:class}

This section proves Theorems~\ref{thm:class} and~\ref{thm:strikes} and Corollary~\ref{cor:chi2}. As in Section~\ref{sec:order}, the density is fixed and the order $\alpha$ varies, but $S$ may contain powers of only one sign. The comparison of orders in Proposition~\ref{prop:key-order} is then not sufficient: if $S(0)$ is finite, $x$ may vanish at a place where $D$ lowers orders. We use differential forms instead. They also treat all quantile functions, including $\Phi^{-1}$, in the same way.

\subsection{Differential forms}\label{subsec:forms}

Let $\KK\subset\LL$ be fields, where $\LL$ is generated over $\KK$ by finitely many elements. A \emph{differential form} of $\LL$ over $\KK$ is a finite sum $\sum_jz_j\dd w_j$ with $z_j,w_j\in\LL$. The computation rules are the usual ones: $\dd(z+w)=\dd z+\dd w$, $\dd(zw)=z\dd w+w\dd z$, and $\dd a=0$ for $a\in\KK$. The elements of $\KK$ are treated as constants, even when they are functions of $\alpha$. For instance, if $\KK=\overline{\mathbb C(\alpha)}$ and $\LL=\KK(x)$, then $\dd(\alpha x^2)=2\alpha x\dd x$. We need three facts; see Rosenlicht~\cite{Rosenlicht1976} for the first two and Stichtenoth~\cite[Chapter~4]{Stichtenoth2009} for the third.
\begin{enumerate}
\item[(F1)] Elements $w_1,\dots,w_m$ of $\LL$ are algebraically independent over $\KK$ if and only if $\dd w_1,\dots,\dd w_m$ are linearly independent over $\LL$. In particular, $\dd w=0$ if and only if $w$ is algebraic over $\KK$. The dimension of the space of forms over $\LL$ is the transcendence degree of $\LL$ over $\KK$.
\item[(F2)] A derivation $D$ of $\LL$ with $D(\KK)\subset\KK$ acts on forms by
\[
\mathcal L(z\dd w)=(Dz)\dd w+z\dd(Dw).
\]
Hence $\mathcal L(\dd w)=\dd(Dw)$, and $\mathcal L(z\,\omega)=(Dz)\,\omega+z\,\mathcal L\omega$ for every form $\omega$.
\item[(F3)] If the transcendence degree is $1$ and $\KK$ is algebraically closed, then at each place with local parameter $\zeta$, a form is a Laurent series in $\zeta$ times $\dd\zeta$. If $w$ has a pole of order $\mu\ge1$, then $\dd w$ has a pole of order $\mu+1$. For every $w\ne0$, the form $\dd w/w$ has at most a simple pole.
\end{enumerate}
A form $\omega$ is \emph{invariant} if $\mathcal L\omega=0$. If $\omega\ne0$ and $z\,\omega$ are invariant, then (F2) gives $Dz=0$.

\begin{lemma}\label{lem:logforms}
Let $\KK$ be algebraically closed, $z\in\LL$, $w_1,\dots,w_m\in\LL\setminus\{0\}$, and $c_1,\dots,c_m\in\KK$. If $\dd z=\sum_jc_j\dd w_j/w_j$, then $z\in\KK$.
\end{lemma}

\begin{proof}
Suppose that $z\notin\KK$. Then $z$ is transcendental over $\KK$ and belongs to a transcendence basis $z,t_2,\dots,t_d$ of $\LL$. Let $\KK'$ be the algebraic closure of $\KK(t_2,\dots,t_d)$ and $\LL'=\KK'\LL$. The relation persists over $\KK'$, the transcendence degree of $\LL'$ over $\KK'$ is $1$, and $z\notin\KK'$. By~$(\ast)$, $z$ has a pole. At this place, $\dd z$ has a pole of order at least $2$, whereas the right-hand side has at most a simple pole, a contradiction.
\end{proof}

\subsection{The two invariant forms of a quantile function}\label{subsec:invariant}

Let $f_*(t)=t^{p_*-1}e^{S_*(t)}$, where $p_*\in\mathbb R$ and $S_*$ is a nonconstant polynomial in $t$ and $1/t$ with complex coefficients, and put $\ell_*=f_*'/f_*$. Let $\KK$ be a differential field and $g\in\KK$. We apply to $g$ a branch of the inverse of an antiderivative of $f_*$. The result $\theta$ satisfies $f_*(\theta)\,D\theta=Dg$. With $\eta\triangleq1/f_*(\theta)$,
\begin{equation}\label{eq:qstep}
D\theta=(Dg)\,\eta,\qquad D\eta=-\ell_*(\theta)\,(Dg)\,\eta^2 .
\end{equation}
The step from $\KK$ to $\KK(\theta,\eta)$ is the common form of all inversions of this paper. The function $\Phi^{-1}$ corresponds to $p_*=1$ and $S_*(t)=-\frac{t^2}2-\frac12\log(2\pi)$; then $\eta=\sqrt{2\pi}\,\xi$ in the notation of~\eqref{eq:quantile-step}. For the quantile function $x=x_\alpha$ itself, we include the normalizing constant of the density in $S$. Then $g=\alpha$, $\theta=x$, and $\eta=y=Dx$, and~\eqref{eq:qstep} is~\eqref{eq:order-ode}.

Define two forms of $\KK(\theta,\eta)$ over $\KK$ by
\begin{equation}\label{eq:Omega}
\Omega_1\triangleq\frac{\dd\eta}\eta+\ell_*(\theta)\dd\theta,\qquad \Omega_2\triangleq\frac{\dd\theta}\eta-g\,\Omega_1 .
\end{equation}

\begin{lemma}\label{lem:invariant}
The forms $\Omega_1$ and $\Omega_2$ are invariant. Moreover, $\dd\Omega_1=0$ and $\dd\Omega_2=-\Omega_1\wedge\Omega_2$.
\end{lemma}

\begin{proof}
By (F2), $\mathcal L(\dd\eta/\eta)=\dd(D\eta/\eta)$ and $\mathcal L(\ell_*(\theta)\dd\theta)=\dd(\ell_*(\theta)\,D\theta)$. Hence $\mathcal L\Omega_1=\dd\big(D\eta/\eta+\ell_*(\theta)\,D\theta\big)=0$ by~\eqref{eq:qstep}. Next,
\[
\mathcal L\left(\frac{\dd\theta}\eta\right)=\frac{\dd(D\theta)}\eta-\frac{D\eta}{\eta^2}\dd\theta=(Dg)\left(\frac{\dd\eta}\eta+\ell_*(\theta)\dd\theta\right)=(Dg)\,\Omega_1 ,
\]
and $\mathcal L(g\,\Omega_1)=(Dg)\,\Omega_1$, so $\mathcal L\Omega_2=0$. The form $\Omega_1$ is closed because $\ell_*(\theta)\dd\theta$ depends on one variable. Finally, $\dd(\dd\theta/\eta)=-\eta^{-2}\dd\eta\wedge\dd\theta=-\Omega_1\wedge\dd\theta/\eta=-\Omega_1\wedge\Omega_2$, and $\dd(g\,\Omega_1)=0$.
\end{proof}

For the quantile function $x$, we denote these forms by
\begin{equation}\label{eq:omega}
\omega_1=\frac{\dd y}y+\ell(x)\dd x=\frac{\dd y}y+(p-1)\frac{\dd x}x+\dd S(x),\qquad \omega_2=\frac{\dd x}y-\alpha\,\omega_1 .
\end{equation}

\begin{example}[The exponential distribution]\label{ex:forms-exp}
Let $p=1$ and $S(x)=-x$. The quantile function is $x=-\log(1-\alpha)$, and $y=Dx=1/(1-\alpha)$ belongs to $\KK$, so $\dd y=0$. Equation~\eqref{eq:omega} gives $\omega_1=-\dd x$ and $\omega_2=(1-\alpha)\dd x+\alpha\dd x=\dd x$. Both forms are invariant, because $\mathcal L(\dd x)=\dd y=0$. Here $\omega_2=c\,\omega_1$ with $c=-1$, and the function $v=(\alpha+c)\,y=-1$ of the next proof is a solution of~\eqref{eq:rational}, as expected for an explicit quantile function.
\end{example}

\subsection{Transcendence degree one}\label{subsec:degree-one}

\begin{lemma}\label{lem:rational}
Let $S$ be a nonconstant polynomial in $x$ and $1/x$, and suppose that~\eqref{eq:rational} has a solution $v$ that is a polynomial in $x$ and $1/x$. Then all nonzero exponents of $S$ have the same sign. If they are positive and $r$ is the largest one, then $p$ is an integer and $p\ge r$. For $S(x)=\beta x^r+\mathrm{const}$ with $r\ge1$ and $\beta\ne0$, a solution exists if and only if $p/r$ is a positive integer.
\end{lemma}

\begin{proof}
Let $j_0\le j_1$ be the lowest and highest exponents in $v$. If $S$ has the highest exponent $r\ge1$, the term of exponent $r-1+j_1$ in $S'v$ is not canceled in~\eqref{eq:rational}, so $r-1+j_1=0$ and $j_1=1-r$. If $S$ also has the lowest exponent $-q\le-1$, the same argument gives $j_0=1+q>j_1$, which is impossible. If all exponents of $S$ are nonnegative, the lowest exponent on the left-hand side is $j_0-1\le-r<0$, with coefficient $(j_0+p-1)$ times that of $x^{j_0}$ in $v$. It must vanish, so $p=1-j_0\ge r$. For $S=\beta x^r+\mathrm{const}$, the exponents of $v$ are $1-r,1-2r,\dots$, the coefficient of $x^{1-(i+1)r}$ is $(ir-p)/(r\beta)$ times that of $x^{1-ir}$, and the recurrence stops if and only if $p=ir$ for some $i\ge1$.
\end{proof}

\begin{proposition}\label{prop:key-class}
Let $S$ be nonconstant, let $\KK$ be an algebraically closed differential field containing $\overline{\mathbb C(\alpha)}$, and let $x\ne0$ and $y=Dx\ne0$ satisfy~\eqref{eq:order-ode}. If $x$ and $y$ are algebraic over an extension of $\KK$ of transcendence degree at most $1$ and if $x\notin\KK$, then~\eqref{eq:rational} has a solution $v$ that is a polynomial in $x$ and $1/x$.
\end{proposition}

\begin{proof}
Set $\LL=\KK(x,y)$, a differential field of transcendence degree $1$ over $\KK$. If $\omega_1=0$, then $\dd S(x)=-\dd y/y-(p-1)\dd x/x$, so $S(x)\in\KK$ by Lemma~\ref{lem:logforms}, and $x\in\KK$, a contradiction. Hence $\omega_1\ne0$. By (F1), $\omega_2=c\,\omega_1$ for some $c\in\LL$, and $Dc=0$ because both forms are invariant. Thus
\begin{equation}\label{eq:prop-forms}
\dd x=(\alpha+c)\,y\,\omega_1 .
\end{equation}

\emph{First case: $c\in\KK$.} Put $v=(\alpha+c)\,y$. It is nonzero by~\eqref{eq:prop-forms}, and since $\alpha+c\in\KK$, $\omega_1=\dd v/v+\ell(x)\dd x$. Equation~\eqref{eq:prop-forms} becomes $\dd x=\dd v+\ell(x)\,v\dd x$. In terms of the derivation $\mathrm d/\mathrm dx$ of $\LL$ over $\KK$,
\[
\frac{\mathrm dv}{\mathrm dx}+\ell(x)\,v=1 .
\]
The average of the conjugates of $v$ over $\KK(x)$ satisfies the same equation, so we may assume $v\in\KK(x)$. If $v$ had a pole of order $\nu\ge1$ at a point $x_0\in\KK\setminus\{0\}$, then $\mathrm dv/\mathrm dx$ would have a pole of order $\nu+1$ there, whereas $\ell(x)\,v$ would have a pole of order at most $\nu$. Hence $v$ is a polynomial in $x$ and $1/x$ with coefficients in $\KK$. Let $\pi:\KK\to\mathbb C$ be a $\mathbb C$-linear map with $\pi(1)=1$. Since the coefficients of $\ell$ lie in $\mathbb C$, applying $\pi$ to the coefficients of $v$ gives a solution with coefficients in $\mathbb C$.

\emph{Second case: $c\notin\KK$.} We show that $D(S(x))\in\KK$. Let $k=\{a\in\KK:Da=0\}$. This field is algebraically closed, because an element of $\KK$ that is algebraic over $k$ has derivative $0$. Since $c$ is transcendental over $\KK$, the field $\LL$ is a finite extension of $\KK(c)$. Let $\LL'\supset\LL$ be a finite Galois extension of $\KK(c)$. The derivation $D$ extends uniquely to $\LL'$ and commutes with the Galois automorphisms. Let $\mathcal C=\{u\in\LL':Du=0\}$. On $\KK(c)$, $D$ acts on the coefficients of numerator and denominator, so the elements of $\KK(c)$ with derivative $0$ are those of $k(c)$. Applying $D$ to the minimal polynomial over $\KK(c)$ of an element of $\mathcal C$ shows that its coefficients lie in $k(c)$. Therefore $\mathcal C$ is algebraic over $k(c)$. Moreover, elements of $\mathcal C$ that are linearly independent over $k(c)$ remain so over $\KK(c)$. Indeed, take a relation $\sum_if_iu_i=0$ with $u_i\in\mathcal C$, $f_i\in\KK(c)$, the smallest possible number of nonzero terms, and one coefficient equal to $1$. Applying $D$ gives the shorter relation $\sum_i(Df_i)u_i=0$, so $Df_i=0$ and $f_i\in k(c)$ for every $i$. Since $\LL'$ has finite degree over $\KK(c)$, $\mathcal C$ is a finite extension of $k(c)$.

\emph{Averaging.} By (F1), $\omega_1=c_1\dd c$ with $c_1\in\LL$. Both $\omega_1$ and $\dd c$ are invariant, so $c_1\in\mathcal C$. Let $\mathcal G$ be the Galois group of $\LL'$ over $\KK(\mathcal C)$. Every $\tau\in\mathcal G$ fixes $c$ and $c_1$, and hence $\omega_1$. By~\eqref{eq:omega}, $\dd\big(S(x)-\tau(S(x))\big)$ is a combination of forms $\dd w/w$, so $S(x)-\tau(S(x))\in\KK$ by Lemma~\ref{lem:logforms}. Let $T$ be the average of $\tau(S(x))$ over $\tau\in\mathcal G$. Then
\begin{equation}\label{eq:average}
T\in\KK(\mathcal C),\qquad S(x)-T\in\KK .
\end{equation}

\emph{The poles of $T$.} Consider a place of $\LL'$ where $T$ has a pole, with local parameter $\zeta$ and $\delta=\ord D\zeta$. By~\eqref{eq:average}, $S(x)$ has a pole of some order $\mu\ge1$ there. If $\delta\le0$, then $D(S(x))$ has order $-\mu+\delta-1$ by~\eqref{eq:orders}, whereas $Dy/y$ and $Dx/x$ have order at least $\delta-1$. This contradicts~\eqref{eq:order-ode}, which reads $D(S(x))=-Dy/y-(p-1)\,Dx/x$. Thus $\delta\ge1$, and $D$ does not lower orders at this place. If $u\in\mathcal C$ takes a finite value $u_0\in\KK$ there, then $D(u-u_0)=-Du_0\in\KK$ has positive order or vanishes, so $Du_0=0$ and $u_0\in k$. Hence the place lies over a place of the function field $\mathcal C$ over $k$. The poles of $T$ therefore lie over a finite set $\Sigma$ of places of $\mathcal C$. The functions of $\KK(\mathcal C)$ whose poles lie over $\Sigma$ with bounded orders are the linear combinations over $\KK$ of the functions of $\mathcal C$ with the same property, because spaces of sections are compatible with extensions of the base field \cite[Proposition~III.9.3]{Hartshorne1977}. We can therefore write
\[
T=\sum_{i=0}^mb_iT_i,\qquad T_i\in\mathcal C,
\]
where $b_0=1$ and $b_0,\dots,b_m\in\KK$ are linearly independent over $k$.

\emph{Separation.} By~\eqref{eq:omega} and~\eqref{eq:average}, $\omega_1-\dd T=\dd y/y+(p-1)\dd x/x$ has at most simple poles. At a place of $\Sigma$, take the local parameter $\zeta$ in $\mathcal C$. The expansions of $\omega_1=c_1\dd c$ and of $\dd T_i$ in powers of $\zeta$ have coefficients in $k$. For $n\ge2$, the coefficient of $\zeta^{-n}\dd\zeta$ in $\omega_1-\dd T_0-\sum_{i\ge1}b_i\dd T_i$ vanishes. Since $1,b_1,\dots,b_m$ are linearly independent over $k$, the coefficient of $\zeta^{-n}\dd\zeta$ in $\dd T_i$ vanishes for every $i\ge1$. Hence $T_i$ has no pole for $i\ge1$, so $T_i\in k$ by~$(\ast)$. By~\eqref{eq:average}, $S(x)=T_0+h$ with $DT_0=0$ and $h\in\KK$, and
\[
D(S(x))=S'(x)\,y=Dh\triangleq\kappa\in\KK .
\]

\emph{Conclusion of the second case.} Since $x$ is transcendental over $\KK$, $S'(x)\ne0$, so $\kappa\ne0$ and $y=\kappa/S'(x)$. Taking logarithmic derivatives and using~\eqref{eq:order-ode} gives
\[
\frac{D\kappa}{\kappa^2}=\left(\frac{S''}{S'^2}-\frac{p-1}{x\,S'}-1\right)(x) .
\]
The left-hand side lies in $\KK$, and $x$ is transcendental over $\KK$, so the rational function on the right-hand side is a constant. Hence $S''-(p-1)S'/x=c'\,S'^2$ for some $c'\in\mathbb C$. Suppose that $c'\ne0$, and let $e'\le e$ be the lowest and highest exponents of $S'$. Comparing highest exponents gives $2e\le e-1$, so $e\le-1$, and in fact $e\le-2$ because $S'$ contains no term in $1/x$. Comparing lowest exponents gives $2e'\ge e'-1$, so $e'\ge-1$, a contradiction. Thus $c'=0$ and $S'(x)=\beta x^{p-1}$ with $\beta\ne0$, where $p$ is a nonzero integer. Then $v=x^{1-p}/\beta$ satisfies~\eqref{eq:rational}.
\end{proof}

\subsection{Transcendence degree two}\label{subsec:degree-two}

We now consider a step in which another quantile function is introduced. In this subsection, all fields consist of functions of $\alpha$ that are meromorphic on a disk, so the elements with derivative $0$ are the complex numbers.

\begin{definition}\label{def:equivalent}
Two functions $f(x)=x^{p-1}e^{S(x)}$ and $f_*(t)=t^{p_*-1}e^{S_*(t)}$ are \emph{equivalent} if there exist a nonconstant algebraic function $\varphi$ and a constant $c\ne0$ such that $f(\varphi(t))\,\varphi'(t)=c\,f_*(t)$ on some disk.
\end{definition}

In other words, an algebraic change of variable carries $f_*(t)\dd t$ to a multiple of $f(x)\dd x$. The powers and exponentials may be complex-valued, and any branch may be used. If $f$ and $f_*$ are equivalent, then the quantile function of $f$ equals $\varphi$ applied to the inverse of an antiderivative of $f_*$, evaluated at an affine function of $\alpha$.

\begin{proposition}\label{prop:transfer}
Let $\KK$ be an algebraically closed differential field containing $\overline{\mathbb C(\alpha)}$, let $g\in\KK$, and let $\theta$ and $\eta$ satisfy~\eqref{eq:qstep} and be algebraically independent over $\KK$. Let $S$ be nonconstant. Suppose that the quantile function $x$ is algebraic over $\KK(\theta,\eta)$ and that $x$ and $y$ are algebraically independent over $\KK$. Then $f$ and $f_*$ are equivalent.
\end{proposition}

\begin{proof}
Let $\LL=\KK(\theta,\eta,x,y)$, of transcendence degree $2$ over $\KK$. By (F1) and~\eqref{eq:Omega}, $\Omega_1,\Omega_2$ form a basis of the space of forms over $\LL$, and so do $\omega_1,\omega_2$. Write
\[
\omega_1=c_1\Omega_1+c_2\Omega_2,\qquad \omega_2=c_3\Omega_1+c_4\Omega_2 .
\]
All four forms are invariant, so $Dc_j=0$ and $c_j\in\mathbb C$. By Lemma~\ref{lem:invariant}, $0=\dd\omega_1=-c_2\,\Omega_1\wedge\Omega_2$, so $c_2=0$. Similarly, $\dd\omega_2=-c_4\,\Omega_1\wedge\Omega_2$ and $\dd\omega_2=-\omega_1\wedge\omega_2=-c_1c_4\,\Omega_1\wedge\Omega_2$. Since $c_4\ne0$, $c_1=1$. Hence
\begin{equation}\label{eq:equal-forms}
\omega_1=\Omega_1,\qquad \omega_2=c_3\Omega_1+c_4\Omega_2 .
\end{equation}
The first equality reads
\begin{equation}\label{eq:first-forms}
\dd\big(S(x)-S_*(\theta)\big)=\frac{\dd\eta}\eta+(p_*-1)\frac{\dd\theta}\theta-\frac{\dd y}y-(p-1)\frac{\dd x}x .
\end{equation}
By Lemma~\ref{lem:logforms}, $S(x)-S_*(\theta)\in\KK$. Since $S$ is nonconstant, $x$ is algebraic over $\KK(\theta)$, and $\dd x=(\partial x)\dd\theta$, where $\partial$ is the derivation of $\overline{\KK(\theta)}$ that vanishes on $\KK$ and satisfies $\partial\theta=1$. The second equality in~\eqref{eq:equal-forms} becomes
\[
\left(\frac{\partial x}y-\frac{c_4}\eta\right)\dd\theta=(\alpha+c_3-c_4g)\,\Omega_1 .
\]
The forms $\dd\theta$ and $\Omega_1$ are linearly independent, so both coefficients vanish and $y=\eta\,\partial x/c_4$. Both sides of~\eqref{eq:first-forms} are zero, and substituting $y$ gives
\begin{equation}\label{eq:log-derivative}
\frac{\partial(\partial x)}{\partial x}+(p-1)\frac{\partial x}x+\partial\big(S(x)\big)=\frac{p_*-1}\theta+\partial\big(S_*(\theta)\big).
\end{equation}
Regard $x$ as an algebraic function $\varphi_\alpha(\theta)$ whose coefficients are analytic functions of $\alpha$. Equation~\eqref{eq:log-derivative} states that $f(\varphi_\alpha(\theta))\,\varphi_\alpha'(\theta)/f_*(\theta)$ does not depend on $\theta$. Fixing a value of $\alpha$ at which the coefficients are analytic and this quotient is finite and nonzero yields the function $\varphi$ of Definition~\ref{def:equivalent}.
\end{proof}

\subsection{The general theorem}\label{subsec:relative}

\begin{theorem}[Relative classification]\label{thm:relative}
Let $\mathcal S$ be a set of functions $f_*(t)=t^{p_*-1}e^{S_*(t)}$, where $p_*\in\mathbb R$ and $S_*$ is a nonconstant polynomial in $t$ and $1/t$. Add to Definition~\ref{def:explicit} a fifth type of step: applying any branch of the inverse of an antiderivative of a function of $\mathcal S$ to a function already obtained. Let $f(x)=x^{p-1}e^{S(x)}$, and let $x_\alpha$ be the quantile function of the corresponding distribution on an interval $I$. Then $\alpha\mapsto x_\alpha$ is obtained in finitely many steps, on some interval, if and only if one of the following conditions holds:
\begin{enumerate}
\item[\textup{(i)}] equation~\eqref{eq:rational} has a solution that is a polynomial in $x$ and $1/x$;
\item[\textup{(ii)}] $f$ is equivalent to $e^{-t^2/2}$ or to a function of $\mathcal S$;
\item[\textup{(iii)}] $p=0$ and $S$ is constant.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Sufficiency.} In case~(i), $(vf)'=(v'+\ell v)f=f$, so $v(x)f(x)$ and $\int f$ differ by a constant. With the normalization $\int_If=1$, $v(x_\alpha)f(x_\alpha)=\alpha+\alpha_0$, and $f(x_\alpha)=1/x_\alpha'$ gives $(\alpha+\alpha_0)\,x_\alpha'=v(x_\alpha)$, a step of type~2. Case~(ii) follows from the remark after Definition~\ref{def:equivalent}. In case~(iii), $\log x_\alpha$ is an affine function of $\alpha$.

\emph{Necessity.} Suppose that none of the three conditions holds. Then $S$ is nonconstant: if $S$ is constant and $p\ne0$, then $v=x/p$ satisfies~\eqref{eq:rational}. Consider a chain $\mathbb C(\alpha)=\KK_0\subset\dots\subset\KK_n$ whose steps are of types~(a)--(d) of Section~\ref{subsec:tower} or of the form
\begin{enumerate}
\item[(e)] $\theta$ and $\eta$ satisfying~\eqref{eq:qstep} with $g\in\KK_i$ and $f_*\in\mathcal S$.
\end{enumerate}
Suppose that $x$ is algebraic over $\KK_{i+1}$. We show that it is algebraic over $\KK_i$. By Proposition~\ref{prop:key-class} and the failure of~(i), equation~\eqref{eq:order-ode} satisfies property~(P) of Section~\ref{subsec:remove}. Lemma~\ref{lem:steps} settles steps~(a)--(c). Steps~(d) and~(e) both have the form~\eqref{eq:qstep}, with $f_*(t)=e^{-t^2/2}/\sqrt{2\pi}$ for~(d). Let $\KK=\overline{\KK_i}$. If $\theta$ and $\eta$ are algebraically dependent over $\KK$, property~(P) applies. If $x$ and $y$ are algebraically dependent over $\KK$, property~(P) applies to the extension $\KK(x,y)$. Otherwise, Proposition~\ref{prop:transfer} shows that $f$ and $f_*$ are equivalent, contrary to the failure of~(ii).

By induction, $x$ is algebraic over $\mathbb C(\alpha)$. Consider the forms of the field $\mathbb C(\alpha,x,y)$ over $\mathbb C$, for which $\dd z=(Dz)\dd\alpha$. Equation~\eqref{eq:order-ode} gives $\dd y/y+(p-1)\dd x/x+\dd S(x)=0$. By Lemma~\ref{lem:logforms}, $S(x)\in\mathbb C$, so $x$ is constant, which is impossible for a quantile function.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:class} and~\ref{thm:strikes} and of Corollary~\ref{cor:chi2}}\label{subsec:class-proofs}

\emph{Proof of Theorem~\ref{thm:class}.} Apply Theorem~\ref{thm:relative} with $\mathcal S=\varnothing$. It remains to show that $f$ is equivalent to $e^{-t^2/2}$ if and only if $p\ne0$ and $S(x)=Ax^{2p}+Bx^p+C$ with $A\ne0$.

Suppose that $f(\varphi(t))\,\varphi'(t)=c\,e^{-t^2/2}$ with $\varphi$ algebraic and nonconstant. Taking logarithmic derivatives,
\[
\frac{\mathrm d}{\mathrm dt}\left(S(\varphi)+\frac{t^2}2\right)=-\frac{\varphi''}{\varphi'}-(p-1)\frac{\varphi'}\varphi .
\]
Lemma~\ref{lem:logforms}, applied to the field $\mathbb C(t,\varphi,\varphi')$ over $\mathbb C$, shows that both sides are zero. Hence $S(\varphi)+t^2/2$ and $\varphi^{p-1}\varphi'$ are constants, and the second one is nonzero. If $p=0$, then $\varphi$ is an exponential function of $t$, which is not algebraic. If $p\ne0$, then $\varphi^p$ is a nonconstant affine function of $t$, and $S(\varphi)$ is a quadratic polynomial in $\varphi^p$. Since $\varphi$ takes all values in some disk, $S(x)=Ax^{2p}+Bx^p+C$ with $A\ne0$. Conversely, if $S$ has this form, then $2p$ is an integer, and $\varphi$ defined by $\sqrt{-2A}\,\big(\varphi^p+\frac B{2A}\big)=t$ is algebraic. It satisfies $S(\varphi)=-\frac{t^2}2+\mathrm{const}$ and $\varphi^{p-1}\varphi'=\mathrm{const}$, so $f$ is equivalent to $e^{-t^2/2}$, and $x_\alpha^p$ is an affine function of $\Phi^{-1}(\beta_0+\beta_1\alpha)$. If $A<0$, the constants are real. If $A>0$, they are complex, and the branch of $\Phi^{-1}$ takes imaginary values. \qed

\emph{Proof of Corollary~\ref{cor:chi2}.} Part~(i) is the case $r=1$ of part~(iii), and part~(ii) follows from part~(i) with $p=\nu/2$, since the $\chi^2$ distribution is a scaled gamma distribution. For part~(iii), let $S(x)=-x^r$. By Lemma~\ref{lem:rational}, condition~(i) of Theorem~\ref{thm:class} holds if and only if $p/r$ is a positive integer. Condition~(ii) holds if and only if $2p=r$, and condition~(iii) never holds. \qed

\begin{lemma}\label{lem:monomial}
Let $S$ contain powers of $x$ of both signs. If $f$ is equivalent to $f_*(t)=t^{p_*-1}e^{S_*(t)}$, where $S_*$ is a nonconstant polynomial in $t$ and $1/t$, then the function $\varphi$ of Definition~\ref{def:equivalent} has the form $\varphi(t)=a\,t^s$ with $a\ne0$ and $s\in\mathbb Q\setminus\{0\}$. Moreover, $p_*=ps$, and $S(a\,t^s)-S_*(t)$ is constant.
\end{lemma}

\begin{proof}
As in the previous proof, Lemma~\ref{lem:logforms} gives
\begin{equation}\label{eq:equivalence-ode}
S(\varphi)=S_*(t)+\kappa,\qquad \frac{\varphi''}{\varphi'}+(p-1)\frac{\varphi'}\varphi=\frac{p_*-1}t ,
\end{equation}
with $\kappa\in\mathbb C$. Let $t_0\in\mathbb C\setminus\{0\}$, and consider a branch of $\varphi$ near $t_0$. The value $S_*(t_0)$ is finite and $S$ has a pole at $0$ and at $\infty$, so $\varphi$ has a finite nonzero limit $\varphi_0$ at $t_0$. Write $\varphi=\varphi_0+a_0(t-t_0)^\rho+\cdots$ with $a_0\ne0$ and $\rho>0$. The second equation in~\eqref{eq:equivalence-ode} shows that $\varphi''/\varphi'$ has no term in $(t-t_0)^{-1}$, so $\rho=1$. A series in fractional powers of $t-t_0$ whose first exponent is $1$ and which is a local solution of the analytic second-order equation in~\eqref{eq:equivalence-ode} is analytic. Therefore $\varphi$ is an algebraic function with no zeros, poles, or branch points in $\mathbb C\setminus\{0\}$, and $\varphi=a\,t^s$ as at the end of the proof of Proposition~\ref{prop:algebraic}. The second equation in~\eqref{eq:equivalence-ode} gives $ps=p_*$.
\end{proof}

\emph{Proof of Theorem~\ref{thm:strikes}.} For $k'\ne0$, let $\omega_{k'}=|k'|/2$ and
\[
f_{k'}(x)=x^{-1/2}\exp\left(-\frac{\omega_{k'}}2\left(x+\frac1x\right)\right).
\]
By~\eqref{eq:iv-X}, $v(k',c)^2/(2|k'|)$ is the quantile of order $\bar c$ of the distribution with density proportional to $f_{k'}$, where $\bar c$ is an affine function of $c$. Applying $v(k',\cdot)$ to a function already obtained therefore amounts to algebraic operations and one step of the fifth type of Theorem~\ref{thm:relative} with $f_*=f_{k'}$. For $k'=0$, it amounts to algebraic operations and $\Phi^{-1}$. We apply Theorem~\ref{thm:relative} to $f=f_k$ and $\mathcal S=\{f_{k'}:k'\ne0,\ |k'|\ne|k|\}$. Condition~(i) fails by Lemma~\ref{lem:rational}, since $S$ contains powers of both signs, and condition~(iii) fails. By Lemma~\ref{lem:monomial}, $f_k$ is not equivalent to $e^{-t^2/2}$, because $S(at^s)$ contains powers of both signs. Suppose that $f_k$ is equivalent to $f_{k'}$. Lemma~\ref{lem:monomial} with $p=p_*=\frac12$ gives $s=1$, and comparing the coefficients of $t$ and of $1/t$ in $S(at)-S_*(t)$ gives $\omega_k\,a=\omega_{k'}$ and $\omega_k/a=\omega_{k'}$. Hence $\omega_k^2=\omega_{k'}^2$ and $|k'|=|k|$, which is excluded. \qed

\begin{remark}\label{rem:other-operations}
The same argument admits many other operations in Theorem~\ref{thm:strikes}: the quantile functions of all gamma distributions, of all distributions of Theorem~\ref{thm:class} whose exponent has powers of one sign, and of $\GIG(p,a,b)$ whenever $p\ne\pm\frac12$ or $ab\ne k^2/4$. By Lemma~\ref{lem:monomial}, the corresponding functions $f_*$ are not equivalent to $f_k$.
\end{remark}

\section{A Fixed Order: a Parameter Varies}\label{sec:noformula}

In this section, quantile order $\alpha\in\oointerval{0}{1}$ is fixed while the coefficients of $S$ vary algebraically with a real parameter $\omega$. We prove Theorem~\ref{thm:general}. The elimination plan mirrors Section~\ref{sec:order}; the main new ingredient is deriving the higher-order nonlinear differential equation satisfied by $x_\alpha(\omega)$.

\subsection{A linear equation}\label{subsec:linear}

Let $f$ be as in~\eqref{eq:class}, with $S=\sum_is_i(\omega)x^i$, where $r\ge1$ and $-q\le-1$ denote the highest and lowest exponents in $S$. Set $\KK_0=\mathbb C(\omega)$, so $\overline{\KK_0}$ is the field of algebraic functions of $\omega$ (on a suitable interval of analyticity), and let $\mathcal A=\overline{\KK_0}[x,x^{-1}]$ be the ring of polynomials in $x$ and $1/x$ with coefficients in $\overline{\KK_0}$. The logarithmic derivatives
\[
\ell_x\triangleq\frac1f\,\frac{\partial f}{\partial x}=\frac{p-1}x+\frac{\partial S}{\partial x},\qquad
\ell_\omega\triangleq\frac1f\,\frac{\partial f}{\partial\omega}=\frac{\partial S}{\partial\omega}
\]
belong to $\mathcal A$, as do $\gamma_j=\frac1f\,\partial_\omega^jf$ (where $\partial_\omega=\partial/\partial\omega$). Let $e_1<e_2$ be the endpoints of $I$ and set
\begin{equation}\label{eq:Gdef}
G(x,\omega)\triangleq\int_{e_1}^xf(s,\omega)\dd s-\alpha\int_{e_1}^{e_2}f(s,\omega)\dd s ,\qquad\text{so that}\qquad G(x_\alpha(\omega),\omega)=0 .
\end{equation}

\begin{lemma}\label{lem:linear}
There exist $n\ge1$, $a_0,\dots,a_n\in \overline{\KK_0}$ with $a_n=1$, and $R\in\mathcal A$ such that $\sum_{j=0}^na_j\,\partial_\omega^jG=Rf$.
\end{lemma}

\begin{proof}
For $U\in\mathcal A$ we have $\partial_x(Uf)=\mathcal D(U)f$, where $\mathcal D(U)=\partial_xU+\ell_xU\in\mathcal A$. The highest-degree term in $\mathcal D(x^i)$ is $r\,s_r\,x^{i+r-1}$, and the lowest-degree term is $-q\,s_{-q}\,x^{i-q-1}$. Hence every element of $\mathcal A$ can be written as an element of $\mathcal D(\mathcal A)$ plus a $\overline{\KK_0}$-linear combination of the finitely many powers $x^i$ with $-q\le i\le r-1$. Consequently, there exists a nontrivial relation $\sum_ja_j\gamma_j=\mathcal D(R)$ with $a_j\in \overline{\KK_0}$, giving $\sum_ja_j\partial_\omega^jf=\partial_x(Rf)$. Integrating in $x$ yields
\[
\sum_ja_j\,\partial_\omega^jG=Rf+\beta(\omega),
\]
where $\beta$ is a linear combination of the boundary values of $Rf$ at $e_1$ and $e_2$. This boundary value vanishes at any infinite endpoint or at $0$; at any finite nonzero endpoint $e$, it is the product of an element of $\overline{\KK_0}$ and $f(e,\omega)$, whose logarithmic derivative lies in $\overline{\KK_0}$. Thus $\beta$ and all its derivatives span a $\overline{\KK_0}$-vector space of dimension at most $2$, so $\beta$ satisfies a linear differential equation over $\overline{\KK_0}$. Applying the corresponding differential operator to both sides eliminates $\beta$ while replacing $R$ by another element of $\mathcal A$. Dividing by the leading coefficient gives $a_n=1$. Finally, $n\ge1$: if $G=Rf$, then $\mathcal D(R)=1$, which is impossible by the degree bounds on $\mathcal D(R)$ above.
\end{proof}

\subsection{The nonlinear equation}\label{subsec:nonlinear}

Let $x=x(\omega)$ satisfy $G(x(\omega),\omega)=0$, put $D=\mathrm d/\mathrm d\omega$, and define
\begin{equation}\label{eq:Lambda}
\Lambda\triangleq\frac{D\big(f(x(\omega),\omega)\big)}{f(x(\omega),\omega)}=\ell_\omega(x)+\ell_x(x)\,Dx .
\end{equation}
Let $g_j(\omega)$ be the value of $\frac1f\partial_\omega^jG$ at $x=x(\omega)$, so $g_0=0$. Differentiating $g_j\,f(x(\omega),\omega)$ and applying Lemma~\ref{lem:linear} yields
\begin{equation}\label{eq:ode}
g_0=0,\qquad g_{j+1}=Dg_j+\Lambda g_j-\gamma_j(x)\,Dx,\qquad \sum_{j=0}^na_jg_j=R(x) .
\end{equation}
Because $g_j$ equals $-D^jx$ plus a polynomial in lower-order derivatives with coefficients in $\mathcal A$, \eqref{eq:ode} is an $n$th-order differential equation for $x(\omega)$ expressing $D^nx$ as a polynomial in $Dx,\dots,D^{n-1}x$ over $\mathcal A$. Notice that it is independent of $\alpha$.

For example, for $\GIG(p,\omega,\omega)$ the linear equation derives from the modified Bessel equation, the order is $2$, and putting $V=\omega\,Dx/x$ yields
\[
\omega\,DV=p\,(1-V^2)+\frac\omega2\left(x(1+V)^2-\frac{(1-V)^2}x\right).
\]

\subsection{Formal antiderivatives of the density}\label{subsec:formal}

Because~\eqref{eq:ode} expands into many terms, it is unwieldy for comparing valuation orders directly; we therefore recast it in the compact operator form~\eqref{eq:nabla}. From now on, $\KK$ denotes an algebraically closed differential field containing $\overline{\KK_0}$, and $\partial_\omega$ acts coefficientwise on series in $x$ over $\KK$. Let $\mathcal H$ be one of the following two rings of formal series:
\begin{enumerate}
\item[(I)] Laurent series in $1/x$, or Laurent series in $x$;
\item[(II)] power series in $x-x_0$, where $x_0\in \KK\setminus\{0\}$.
\end{enumerate}
Thus~(I) corresponds to $x$ near $\infty$ or $0$ (where $S$ blows up), and~(II) to $x$ near a regular point of $\log f$. In both cases, $\mathcal A\subset\mathcal H$.

\begin{lemma}\label{lem:formal}
There exists a nonzero $H\in\mathcal H$ such that $\partial_xH+\ell_xH=1$; in case \textup{(II)} we choose $H=(x-x_0)+\cdots$. Moreover,
\[
Y\triangleq\sum_{j=0}^na_j(\partial_\omega+\ell_\omega)^jH-R
\]
satisfies $\partial_xY+\ell_xY=0$, and in case \textup{(I)}, $Y=0$.
\end{lemma}

Intuitively, $Hf$ is a formal antiderivative of $f$ that satisfies the linear equation of Lemma~\ref{lem:linear} up to a term $Yf$ independent of $x$.

\begin{proof}
In case~(II), the coefficients of $H$ are determined recursively. In case~(I), the equation reads $H=\frac1{\ell_x}(1-\partial_xH)$. Near $x=\infty$, $\ell_x\sim r\,s_r\,x^{r-1}$, so $\partial_xH/\ell_x$ is smaller than $H$ by a factor of order $x^{-r}$ and the coefficients are again determined recursively; the same holds near $0$ with $x^q$. The operators $\partial_x+\ell_x$ and $\partial_\omega+\ell_\omega$ commute because $\partial_\omega\ell_x=\partial_x\ell_\omega$. Therefore
\[
(\partial_x+\ell_x)Y=\sum_ja_j(\partial_\omega+\ell_\omega)^j1-(\partial_x+\ell_x)R=\sum_ja_j\gamma_j-\mathcal D(R)=0 .
\]
In case~(I), if $Y\ne0$, then $\ell_xY$ contains a power of $x$ absent from $\partial_xY$, forcing $Y=0$.
\end{proof}

Now let $x$ lie in a field of series equipped with a derivation $D$ extending that of $\KK$, such that substituting $x$ into elements of $\mathcal H$ is well defined. Suppose that $x$ satisfies~\eqref{eq:ode}, and set $\nabla z=Dz+\Lambda z$ with $\Lambda=\ell_\omega(x)+\ell_x(x)Dx$. Then
\begin{equation}\label{eq:nabla}
\sum_{j=0}^na_j\nabla^j\big(H(x)\big)=Y(x) .
\end{equation}
Indeed, set $H_j=(\partial_\omega+\ell_\omega)^jH$. Since $D(U(x))=(\partial_\omega U)(x)+(\partial_xU)(x)\,Dx$ for $U\in\mathcal H$ and $(\partial_x+\ell_x)H_j=(\partial_\omega+\ell_\omega)^j1=\gamma_j$, we obtain $\nabla(H_j(x))=H_{j+1}(x)+\gamma_j(x)\,Dx$. By~\eqref{eq:ode}, $\nabla g_j=g_{j+1}+\gamma_j(x)\,Dx$, so $d_j=H_j(x)-g_j$ satisfies $\nabla d_j=d_{j+1}$ with $d_0=H(x)$ (as $g_0=0$). Hence $\sum_ja_j\nabla^j(H(x))=\sum_ja_jH_j(x)-\sum_ja_jg_j=Y(x)$.

\subsection{The key proposition}\label{subsec:places}

The next proposition is the parametric counterpart of Proposition~\ref{prop:key-order}. Again we substitute local series into the differential equation and balance lowest-order terms, using the compact operator form~\eqref{eq:nabla} to handle arbitrary order $n$ cleanly.

\begin{proposition}\label{prop:key}
Let $x=x(\omega)\ne0$ be a solution of~\eqref{eq:ode}. Suppose that $x,Dx,\dots,D^{n-1}x$ are algebraic over an extension of $\KK$ of transcendence degree at most $1$. Then $x\in \KK$.
\end{proposition}

\begin{proof}
Suppose that $x\notin \KK$, and set $\LL=\KK(x,Dx,\dots,D^{n-1}x)$. By~\eqref{eq:ode}, $D$ maps $\LL$ into $\LL$, so Section~\ref{subsec:vocabulary} applies. Fix a place of $\LL$ with local parameter $\zeta$ and put $\delta=\ord D\zeta$. The coefficients of $S$ and $R$, as well as the $a_j$, lie in $\KK$, so each has order $0$ (or vanishes).

\emph{Places where $x=\infty$ or $x=0$: $\Lambda$ and $Dx/x$ have no pole.} Set $h=H(x)\ne0$ with $H$ as in case~(I), so $\sum_ja_j\nabla^jh=0$. Suppose that $\delta\le0$. The order of $S(x)$ is $-\mu$ with $\mu\ge1$. By~\eqref{eq:orders}, $D(S(x))$ has order $-\mu+\delta-1$, while $(p-1)\,Dx/x$ has order at least $\delta-1$, so $\Lambda=D(S(x))+(p-1)\,Dx/x$ has order $-\mu+\delta-1$. Because $D$ lowers orders by at most $1-\delta<\mu+1-\delta$, the operator $\nabla$ lowers orders by $\mu+1-\delta$ exactly, and
\[
\ord\nabla^jh=\ord h-j\,(\mu+1-\delta) .
\]
In the sum, the $j=n$ term has strictly lowest order and cannot cancel. Hence $\delta\ge1$, so $D$ does not lower orders and $Dx/x$ has no pole. If $\Lambda$ had a pole, $\nabla$ would lower every order by the order of that pole, yielding the same contradiction.

\emph{Other places: $\Lambda$ and $Dx$ have no pole.} Here $x$ takes a value $x_0\in \KK\setminus\{0\}$. Let $i\ge1$ be the order of $x-x_0$, and take $H=(x-x_0)+\cdots$ as in case~(II). Suppose that $Dx$ has a pole of order $\rho\ge1$. Since $D(x-x_0)=Dx-Dx_0$, \eqref{eq:orders} forces $\delta\le0$ and $i+\delta-1=-\rho$, i.e., $1-\delta=i+\rho$. Because $\Lambda$ has order at least $-\rho$, for any element $z$ of nonzero order $\nu$ the leading term of $\nabla z$ is that of $Dz$, of order $\nu-(i+\rho)$. Starting from $h=H(x)$, which has order $i$, we find
\[
\ord\nabla^jh=i-j\,(i+\rho),
\]
none of which vanishes. For $j=n\ge1$ this order is negative and strictly lower than all earlier terms, whereas $Y(x)$ has no pole, contradicting~\eqref{eq:nabla}. Thus $Dx$ has no pole, and neither does $\Lambda$.

\emph{Conclusion.} Since $\Lambda$ has no poles anywhere on the curve, $\Lambda\in \KK$ by~$(\ast)$. Likewise $Dx/x$ has no poles, so $Dx=\lambda x$ for some $\lambda\in \KK$, turning~\eqref{eq:Lambda} into a polynomial identity in $x$ and $1/x$. Because $x$ is transcendental over $\KK$, equating coefficients of $x^r$ gives $Ds_r+r\lambda s_r=0$, so $y=x\,s_r^{1/r}$ satisfies $Dy=0$. As $x$ and $s_r$ are functions of $\omega$, having zero derivative forces $y$ to be a constant in $\mathbb C$ (even if $\KK$ contains the auxiliary variables of Lemma~\ref{lem:steps}). Therefore $x=y\,s_r^{-1/r}\in\overline{\KK_0}\subset \KK$, a contradiction.
\end{proof}

Thus equation~\eqref{eq:ode} satisfies property~(P) of Section~\ref{subsec:remove}.

\subsection{Removing the inverse of the normal distribution function}

With property~(P) established, Lemma~\ref{lem:steps} eliminates steps~(a)--(c). It remains to rule out step~(d) for the higher-order equation~\eqref{eq:ode}; expanding $x$ as a Puiseux series in decreasing powers of $\xi$, we combine the recurrence~\eqref{eq:ode} and the formal-antiderivative identity~\eqref{eq:nabla} with Lemma~\ref{lem:three} to force $x\in\KK$.

\begin{proposition}\label{prop:remove}
Let $\KK_i\subset \KK_{i+1}$ be as in one of the steps \textup{(a)--(d)}, and let $x\ne0$ be a solution of~\eqref{eq:ode}. If $x$ is algebraic over $\KK_{i+1}$, then $x$ is algebraic over $\KK_i$.
\end{proposition}

\begin{proof}
We may adjoin to $\KK_i$ and $\KK_{i+1}$ the coefficients of $S$, which are algebraic over $\mathbb C(\omega)$. For steps~(a), (b), and~(c), the result follows from Lemma~\ref{lem:steps}. For step~(d) we reuse the notation of Section~\ref{subsec:stepd}, with~(1), (2), and~(3) referring to Lemma~\ref{lem:three}: assuming $\theta$ and $\xi$ are algebraically independent over $\KK=\overline{\KK_i}$, we expand $x$ in decreasing powers of $\xi$ with coefficients in $\FF$.

\emph{The series $x$ has degree $0$.} Otherwise $S(x)$ has degree $\mu>0$. By~\eqref{eq:lead} and~(1), $D(S(x))$ has degree $\mu+1$, while $(p-1)\,Dx/x$ has degree at most $1$. Thus $\Lambda$ has degree $\mu+1>1$, and $\nabla$ raises every degree by $\mu+1$. Taking $h=H(x)\ne0$ from case~(I) of Lemma~\ref{lem:formal}, the $j=n$ term in $\sum_ja_j\nabla^jh=0$ has strictly highest degree, which is impossible.

Hence $x=a+\cdots$, where $a\in \FF\setminus\{0\}$ and omitted terms contain negative powers of $\xi$.

\emph{We have $a\in \KK$.} Suppose that $a\notin \KK$. Then $Dx=g\,(\partial a)\xi+\cdots$ and $\Lambda=g\,w\,\xi+\cdots$, with $w=\ell_x(a)\,\partial a=\partial(S(a))+(p-1)\,\partial a/a$ and remainder of degree less than $1$. By~\eqref{eq:ode}, $g_j$ has degree at most $j$, and the coefficient of $\xi^j$ in $g_j$ is $-g^jy_j$, where
\[
y_1=\partial a\ne0,\qquad y_{j+1}=(\partial+j\theta+w)\,y_j .
\]
Because $R(x)$ has degree at most $0$, the relation $\sum_ja_jg_j=R(x)$ forces $y_n=0$, contradicting~(3).

\emph{We have $x=a$.} Suppose instead that $x=a+b\xi^{-\rho}+\cdots$ with $\rho>0$ and $b\in \FF\setminus\{0\}$. Put $h=H(x)$, where $H=(x-a)+\cdots$ is given by case~(II) of Lemma~\ref{lem:formal} at $x_0=a$; then $h=b\xi^{-\rho}+\cdots$. The degree of $Dx$ is at most $\max(0,1-\rho)$, so $\Lambda$ has degree strictly less than $1$, and the leading term of $\nabla^jh$ is $g^jb_j\xi^{j-\rho}$ with
\[
b_0=b,\qquad b_{j+1}=D_{j-\rho}\,b_j ,
\]
as long as $b_j\ne0$. If $b_j\ne0$ and $b_{j+1}=0$, then~(1) forces $\rho=j\ge1$ and $b_j=D_{-1}b_{j-1}\in \KK$, contradicting~(2). Hence every $b_j$ is nonzero, and the left-hand side of~\eqref{eq:nabla} has leading term $g^nb_n\xi^{n-\rho}$. The right-hand side is $Y(x)=Y_0+\cdots$ with $Y_0\in \KK$; since $\partial_xY+\ell_xY=0$, either $Y_0\ne0$ or $Y=0$. Matching degrees yields $\rho=n$ and $g^nb_n=Y_0$, so $b_n=D_{-1}b_{n-1}$ is a nonzero element of $\KK$, again contradicting~(2). Thus $x=a\in \KK$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:general}}\label{subsec:end}

Suppose that $x_\alpha$ belongs to the last field of an explicit chain. It satisfies~\eqref{eq:ode}, and repeated application of Proposition~\ref{prop:remove} descends through the chain to show that $x_\alpha$ is algebraic over $\KK_0=\mathbb C(\omega)$. \qed

\section{Algebraic Quantiles}\label{sec:algebraic}

Theorem~\ref{thm:general} reduces the classification of explicit parametric quantiles to identifying those that are algebraic functions of $\omega$. We carry this out by analytic continuation to complex values of $\omega$ (the required background is summarized in Appendix~\ref{app:continuation}). The guiding principle is simple: any algebraic function that is not a constant multiple of a rational power of $\omega$ has a zero, a pole, or a branch point in $\mathbb C\setminus\{0\}$, which conflicts with the integral identity defining the quantile.

\subsection{Analytic continuation}\label{subsec:continuation}

Let $\Omega=\mathbb C\setminus\{0\}$ and $I=\oointerval{0}{\infty}$. In this section, the coefficients of $S$ are polynomials in $\omega$ and $1/\omega$, and we assume that the coefficients $s_r$ and $s_{-q}$ of the highest and lowest powers of $x$ have no zeros in $\Omega$. We denote by $\widetilde\Omega$ the universal covering of $\Omega$, that is, the Riemann surface on which $\log\omega$ is single-valued.

\begin{lemma}\label{lem:continuation}
The functions $\int_0^xf(s,\omega)\dd s$ and $\int_0^\infty f(s,\omega)\dd s$ extend to analytic functions on $\widetilde\Omega\times\widetilde\Omega$ and on $\widetilde\Omega$, respectively.
\end{lemma}

\begin{proof}
Let $\mathcal O=\mathbb C[\omega,\omega^{-1}]$. Since $s_r$ and $s_{-q}$ are units in $\mathcal O$, the reduction in the proof of Lemma~\ref{lem:linear} works with coefficients in $\mathcal O$: every polynomial in $x$ and $1/x$ over $\mathcal O$ is the sum of some $\mathcal D(U)$ and an $\mathcal O$-linear combination of the powers $x^i$ for $i\in J$, where $J$ is a finite set containing $0$. Set $\mathcal E_i=\int_0^xs^if\dd s$ for $i\in J$. Since $\partial_\omega f=(\partial_\omega S)f$, there exist $A_{il}\in\mathcal O$ and polynomials $R_i$ in $x$ and $1/x$ such that
\[
\partial_\omega \mathcal E_i=\sum_{l\in J}A_{il}\mathcal E_l+R_if ,\qquad \partial_x\mathcal E_i=x^if .
\]
For fixed $x$, this is a linear differential system whose coefficients are analytic in $\Omega$. Solutions of a linear differential system have no singularities other than those of its coefficients, so they extend analytically to $\widetilde\Omega$, and then to all $x\in\widetilde\Omega$ by integration in $x$. The same argument applies to the integral over $\oointerval{0}{\infty}$, without the boundary term $R_if$.
\end{proof}

\begin{proposition}\label{prop:algebraic}
Under these hypotheses, if the quantile $x_\alpha$ is an algebraic function of $\omega$ on some interval, then $x_\alpha=A\,\omega^\nu$ with $A>0$ and $\nu\in\mathbb Q$.
\end{proposition}

\begin{proof}
Let $\mathcal E(x,\omega)$ and $\mathcal M(\omega)$ be the two functions of Lemma~\ref{lem:continuation}. The algebraic function $x(\omega)=x_\alpha(\omega)$ continues analytically along every path in $\Omega$ avoiding finitely many points, preserving the identity $\mathcal E(x(\omega),\omega)=\alpha\,\mathcal M(\omega)$. Fix $\omega_0\in\Omega$ and consider a branch of $x(\omega)$ near $\omega_0$; it has a finite or infinite limit $x_0$ at $\omega_0$.

\emph{If $x_0$ is finite and nonzero,} then $\partial_x\mathcal E(x_0,\omega_0)=f(x_0,\omega_0)\ne0$. By the implicit function theorem, $x(\omega)$ is analytic at $\omega_0$, with no branch point.

\emph{The other cases are impossible.} Suppose that $x_0=\infty$. Near $\omega_0$, $x(\omega)=B\,(\omega-\omega_0)^{-i/e}(1+\cdots)$ with $B\ne0$ and $i,e\ge1$. Letting $\omega\to\omega_0$ along a direction (on the covering defined by $(\omega-\omega_0)^{1/e}$) for which $s_r(\omega_0)\,B^r(\omega-\omega_0)^{-ir/e}$ is real and positive, we have $\operatorname{Re}S(x(\omega),\omega)\to+\infty$, increasing along the segment from $x/|x|$ to $x=x(\omega)$ up to lower-order terms. Integrating by parts along this segment shows that $\mathcal E(x,\omega)=\frac{f(x,\omega)}{\ell_x(x,\omega)}(1+o(1))$ is unbounded, whereas $\mathcal M$ stays bounded near $\omega_0$, a contradiction. The case $x_0=0$ is analogous, with $s_{-q}$ in place of $s_r$.

Consequently, $x(\omega)$ is an algebraic function with no zeros, poles, or branch points in $\Omega$. Hence $x(\omega^e)$ is a rational function of $\omega$ for some $e\ge1$ whose only zeros and poles lie at $0$ and $\infty$, giving $x=A\,\omega^\nu$.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:noformula}, of Theorem~\ref{thm:iv}, part (ii), and of Corollary~\ref{cor:iv-order}}\label{subsec:proofs}

\emph{Proof of Theorem~\ref{thm:noformula}.} The function $X=X_{p,\alpha}(\omega)$ is the quantile of $\GIG(p,\omega,\omega)$, whose density is proportional to $x^{p-1}e^{-\omega(x+1/x)/2}$. This has the form~\eqref{eq:class} with $s_1=s_{-1}=-\frac\omega2$. If $X$ is explicit on some interval, it is algebraic by Theorem~\ref{thm:general}, and hence $X=A\,\omega^\nu$ by Proposition~\ref{prop:algebraic}. As $\omega\to\infty$, the distribution concentrates at $x=1$ (the unique maximum of $-(x+1/x)$), so $X\to1$. Therefore $X=1$ for all $\omega>0$, meaning that
\[
\int_0^1x^{p-1}e^{-\omega(x+1/x)/2}\dd x=\alpha\int_0^\infty x^{p-1}e^{-\omega(x+1/x)/2}\dd x,\qquad\omega>0 .
\]
If $p>0$, the left-hand side remains bounded as $\omega\to0^+$ while the integral on the right-hand side diverges to $\infty$, a contradiction. The case $p<0$ follows identically via $x\mapsto1/x$. Hence $p=0$, and the same substitution shows that the left-hand side is half the integral on the right-hand side, forcing $\alpha=\frac12$. This proves~(ii). Conversely, for $p=0$ this yields $X_{0,1/2}=1$, which gives~(i) by~\eqref{eq:scale}. \qed

\emph{Proof of Theorem~\ref{thm:iv}, part} (ii). For $k>0$ we have $\bar c=c$, so by~\eqref{eq:iv-X} the function $\mathcal X\triangleq v(k,c)^2/(2k)$ coincides with $X_{1/2,c}(\frac k2)$. By Theorem~\ref{thm:noformula}, $v(k,c)$ is not an explicit function of $k$ on any interval in $\oointerval{0}{\infty}$.

For fixed $c$, the function $v(k,c)$ is analytic in $k$ on the entire domain $e^k>1-c$ by the implicit function theorem, since the right-hand side of~\eqref{eq:bs} is analytic in $(k,v)$ with positive derivative with respect to $v$. Thus $\mathcal X$, as a function of $\omega=\frac k2$, satisfies equation~\eqref{eq:ode} for $\GIG(\frac12,\omega,\omega)$ on $k<0$ as well. If $v(\cdot,c)$ were explicit on some interval in $\oointerval{-\infty}{0}$, the proof of Theorem~\ref{thm:general} (which uses only~\eqref{eq:ode}) would imply that $\mathcal X$ is algebraic there, and hence everywhere by analytic continuation of the algebraic relation, contradicting the case $k>0$.

Finally, replacing $k$ by the strike $K$ changes nothing: since $K=Fe^k$ and $k=\log(K/F)$, a function is explicit in $K$ if and only if it is explicit in $k$. \qed

\emph{Proof of Corollary~\ref{cor:iv-order}.} In the price variable, $v_c=1/\phi(d_1)$, where $d_{1,2}=-k/v\pm v/2$ and $\phi=\Phi'$. Differentiating gives
\[
v^3 v_{cc}=\big(v^4/4-k^2\big)v_c^2 .
\]
In the strike variable, $\partial_k c_k(v)=-e^k\Phi(d_2)$ at fixed $v$. Since $\phi(d_1)=e^k\phi(d_2)$, implicit differentiation yields $v_k=\Phi(d_2)/\phi(d_2)$. Using $\frac{\mathrm d}{\mathrm dt}\big(\Phi(t)/\phi(t)\big)=1+t\Phi(t)/\phi(t)$, we obtain
\[
v_{kk}=
\left(1+\left(-\frac{k}{v}-\frac v2\right)v_k\right)
\left(-\frac1v+\left(\frac{k}{v^2}-\frac12\right)v_k\right).
\]
Since $v>0$, clearing denominators produces the required second-order algebraic differential equation. An equation of order zero or one would make $v$ explicit in the sense of Definition~\ref{def:explicit}, contradicting Theorem~\ref{thm:iv}. \qed

\subsection{Proof of Theorem~\ref{thm:iv}, part (iii)}\label{subsec:forward}

When only the forward price varies, $k$ and $c$ vary simultaneously. The coefficients of the density then involve $\log F$, and the order of the quantile is no longer fixed. The next proposition extends Theorem~\ref{thm:general} to this situation.

\begin{proposition}\label{prop:base}
Let $\KK_0$ be a differential field of meromorphic functions of $\omega$, generated over $\mathbb C(\omega)$ by finitely many functions. Let $I$, $p$, and $S$ be as in Theorem~\ref{thm:order}, where the coefficients of $S$ are now functions of $\omega$ in $\overline{\KK_0}$, and let $\alpha(\omega)\in\overline{\KK_0}$ take values in $\oointerval{0}{1}$. Let $x(\omega)$ be the quantile of order $\alpha(\omega)$ of the distribution on $I$ with density proportional to $x^{p-1}e^{S(x)}$. If $x(\omega)$ belongs to the last field of a chain $\KK_0\subset\KK_1\subset\dots\subset\KK_n$ with steps of types \textup{(a)--(d)} of Section~\ref{subsec:tower}, then $x(\omega)$ is algebraic over $\KK_0$.
\end{proposition}

\begin{proof}
Section~\ref{sec:noformula} uses only that $\KK_0$ is a differential field that contains $\mathbb C(\omega)$ and that the coefficients of $S$ lie in $\overline{\KK_0}$. The constancy of the order is used only in Lemma~\ref{lem:linear}. It therefore suffices to extend this lemma to
\[
G(x,\omega)=\mathcal E(x,\omega)-\alpha(\omega)\,\mathcal M(\omega),\qquad \mathcal E(x,\omega)=\int_{e_1}^xf(s,\omega)\dd s,\qquad \mathcal M(\omega)=\int_{e_1}^{e_2}f(s,\omega)\dd s .
\]
The proof of Lemma~\ref{lem:linear} gives a linear differential operator $\mathsf L_1$ in $\partial_\omega$ with coefficients in $\overline{\KK_0}$ such that $\mathsf L_1\mathcal E=R_1f$ with $R_1\in\mathcal A$. It also shows that $\mathcal M$ satisfies a linear differential equation over $\overline{\KK_0}$. The derivatives of $\alpha\,\mathcal M$ then span a finite-dimensional vector space over $\overline{\KK_0}$, and $\mathsf L_1(\alpha\,\mathcal M)$ belongs to it. Hence $\mathsf L_2\mathsf L_1(\alpha\,\mathcal M)=0$ for some nonzero linear operator $\mathsf L_2$ over $\overline{\KK_0}$. Since $\partial_\omega(Uf)=(\partial_\omega U+\ell_\omega U)f$ for $U\in\mathcal A$, $\mathsf L_2\mathsf L_1G=\mathsf L_2(R_1f)=Rf$ with $R\in\mathcal A$. Dividing by the leading coefficient gives the statement of Lemma~\ref{lem:linear}, and the order of the operator is at least $1$ for the same reason as there. The function $x(\omega)$ satisfies $G(x(\omega),\omega)=0$ and $\partial_xG=f$, so~\eqref{eq:ode} and the rest of Section~\ref{sec:noformula} apply without change.
\end{proof}

\emph{Proof of Theorem~\ref{thm:iv}, part} (iii). Put $C_T=e^{rT}C>0$ and $v(F)=v\big(\log(K/F),C_T/F\big)$ for $C_T<F<C_T+K$. By the implicit function theorem applied to~\eqref{eq:bs}, $v(F)$ is analytic on this interval. Suppose that it is explicit on some subinterval. After shrinking it, we may assume that it does not contain $K$. By~\eqref{eq:iv-X}, $x(F)=v(F)^2/(2|k|)$ is the quantile of order $\bar c$ of $\GIG\big(\frac12,\frac{|k|}2,\frac{|k|}2\big)$, where $k=\log K-\log F$. By~\eqref{eq:relative},
\[
\bar c=\frac{C_T}F\quad(F<K),\qquad \bar c=1-e^{-k}(1-c)=1-\frac{F-C_T}K\quad(F>K).
\]
Let $\KK_0=\mathbb C(F,\log F)$. The coefficients $-|k|/4$ of $x$ and $1/x$ in $S$ and the order $\bar c$ belong to $\KK_0$. Adjoining $\log F$ to every field of a chain that contains $v(F)$ gives a chain that starts at $\KK_0$. By Proposition~\ref{prop:base}, $x(F)$ is algebraic over $\mathbb C(F,\log F)$, and so is $v(F)$. Thus
\begin{equation}\label{eq:forward-relation}
\sum_{j=0}^mA_j(F,\log F)\,v(F)^j=0,
\end{equation}
where the $A_j$ are polynomials, not all zero. By analytic continuation, \eqref{eq:forward-relation} holds for all $F\in\oointerval{C_T}{C_T+K}$.

Now let $F$ decrease to $C_T$. Then $k$ stays bounded and $c=C_T/F\to1$, so $v(F)\to\infty$. By~\eqref{eq:bs},
\[
1-c_k(v)=\Phi\left(\frac kv-\frac v2\right)+e^k\,\Phi\left(-\frac kv-\frac v2\right),
\]
and $\log\Phi(-t)\sim-t^2/2$ as $t\to\infty$. Hence $\log(1-c_k(v))\sim-v^2/8$ uniformly for bounded $k$. Since $1-c=(F-C_T)/F$,
\begin{equation}\label{eq:forward-asymptotics}
v(F)^2\sim8\log\frac1{F-C_T}\qquad(F\to C_T^+).
\end{equation}
On the other hand, the functions $F$ and $\log F$ are analytic at $F=C_T>0$. The coefficients $A_j(F,\log F)$ are therefore analytic there, and they are not all identically zero because $F$ and $\log F$ are algebraically independent. By Puiseux's theorem, a solution of~\eqref{eq:forward-relation} satisfies $v(F)\sim B\,(F-C_T)^\rho$ with $B\ne0$ and $\rho\in\mathbb Q$. This contradicts~\eqref{eq:forward-asymptotics}. \qed

\section{The Gamma Distribution}\label{sec:gamma}

We now prove Theorem~\ref{thm:gamma}. The independent variable is the shape $p$, and a prime denotes differentiation with respect to $p$. Set $x=x_\alpha(p)$ and
\[
X=X(p)=\big(\alpha\,\Gamma(1+p)\big)^{1/p}=e^{-\lambda/p}\,\Gamma(1+p)^{1/p},\qquad \lambda=\log\frac1\alpha>0 .
\]
The function $\Gamma(1+p)^{1/p}$ is analytic and nonzero near $p=0$, and $X(p)$ decays faster than every power of $p$ as $p\to0^+$. The proof has three parts. The quantile is a power series in $X$; an algebraic differential equation for $x$ then becomes an identity between functions of two independent variables; for a fixed value of $p$, this identity is a polynomial relation between integrals that are algebraically independent.

\subsection{Expansion of the quantile}

For $|p|<1$ and $x\in\mathbb C$, let
\begin{equation}\label{eq:M}
M(p,x)\triangleq1+p\sum_{j\ge1}\frac{(-x)^j}{(p+j)\,j!},\qquad\text{so that}\qquad \int_0^xs^{p-1}e^{-s}\dd s=\frac{x^p}p\,M(p,x)\quad(p,x>0).
\end{equation}
The function $\frac1p\log M(p,x)$ is analytic near $(0,0)$ and vanishes for $x=0$. The definition of the quantile, $x^pM(p,x)=\alpha\,\Gamma(1+p)$, is equivalent to
\begin{equation}\label{eq:X}
x\,M(p,x)^{1/p}=X(p) .
\end{equation}
Since $x_\alpha(p)\to0$ as $p\to0^+$, the implicit function theorem gives, for small $p>0$,
\begin{equation}\label{eq:chi}
x_\alpha(p)=\chi\big(p,X(p)\big),\qquad \chi(p,X)=X+\frac{X^2}{p+1}+O(X^3),
\end{equation}
where $\chi$ is analytic near $(0,0)$.

\subsection{Two independent variables}

The function $b(p)\triangleq X'(p)/X(p)=\frac\lambda{p^2}+\big(\frac1p\log\Gamma(1+p)\big)'$ is meromorphic near $p=0$, with a double pole at $0$. For a function $\Theta(p,X)$, set $\mathfrak D\Theta=\partial_p\Theta+b\,X\,\partial_X\Theta$. Then
\[
\frac{\mathrm d}{\mathrm dp}\Theta\big(p,X(p)\big)=(\mathfrak D\Theta)\big(p,X(p)\big),
\]
so $x^{(j)}=(\mathfrak D^j\chi)(p,X(p))$, and $p^{2j}\,\mathfrak D^j\chi$ is analytic near $(0,0)$.

Suppose that $P(x,x',\dots,x^{(n)})=0$ on an interval, where $P\ne0$ has coefficients in $\mathcal B$. Since $x_\alpha$ is analytic on $\oointerval{0}{\infty}$ and $U$ is connected and contains $\cointerval{0}{\infty}$, the relation holds for all $p>0$ outside the poles of the coefficients. Multiplying by a power of $p$, we may assume that
\[
\Theta(p,X)\triangleq p^N\,P\big(\chi,\mathfrak D\chi,\dots,\mathfrak D^n\chi\big)
\]
is analytic near $(0,0)$. It satisfies $\Theta(p,X(p))=0$ for all small $p>0$. We claim that $\Theta$ vanishes identically. Otherwise, write $\Theta(p,X)=\sum_{i\ge0}a_i(p)X^i$, and let $a_i$ be the first nonzero coefficient. As $p\to0^+$, $a_i(p)\sim a\,p^j$ for some $a\ne0$ and $j\ge0$, while the sum of the following terms divided by $X^i$ is $O(X(p))$, which is smaller than every power of $p$, a contradiction.

By~\eqref{eq:X}, $(p,x)$ can be used as coordinates in place of $(p,X)$. In these coordinates, $\mathfrak D=\partial_p+H\,\partial_x$ with $H=\mathfrak D\chi$. To compute $H$, apply $\mathfrak D$ to $\log X=\log x+\frac1p\log M(p,x)$ and use $x\,\partial_xM=p\,(e^{-x}-M)$, which follows from~\eqref{eq:M}. This gives
\begin{equation}\label{eq:H}
H=x\,e^x\left(b\,M+\frac{M\log M}{p^2}-\frac{\partial_pM}p\right).
\end{equation}
The identity $\Theta\equiv0$ becomes
\begin{equation}\label{eq:gamma-identity}
P\big(x,\,H,\,\mathfrak DH,\dots,\mathfrak D^{n-1}H\big)=0
\end{equation}
for all $(p,x)$ near $(0,0)$ with $p\ne0$. By induction on $j\ge1$, \eqref{eq:H} gives
\begin{equation}\label{eq:gamma-triangular}
\mathfrak D^{j-1}H=-\frac{x\,e^x}p\,\partial_p^jM+Q_j ,
\end{equation}
where $Q_j$ is a rational function of $x$, $e^x$, $\log M$, $M$, $\partial_pM,\dots,\partial_p^{j-1}M$ whose coefficients are functions of $p$. Indeed, $\mathfrak D$ applied to such an expression involves derivatives $\partial_p^iM$ with $i\le j$ only, because $\partial_x\partial_p^iM=\partial_p^i\big(p\,(e^{-x}-M)\big)/x$ and $H$ involves only $M$ and $\partial_pM$.

\subsection{Algebraic independence}

Fix an irrational number $p>0$, close to $0$, at which the coefficients of $P$ are analytic and not all zero. From now on, all functions depend on $x$ only, on a small interval $\oointerval{0}{\varepsilon}$. Let
\[
I_j(x)=\int_0^xs^{p-1}(\log s)^j\,e^{-s}\dd s,\qquad \FF=\mathbb C(x,\log x,e^x,x^p) .
\]

\begin{lemma}\label{lem:independent}
For every $n\ge0$, the functions $\log I_0,I_0,I_1,\dots,I_n$ are algebraically independent over $\FF$.
\end{lemma}

\begin{proof}
We use a theorem of Ostrowski~\cite{Ostrowski1946}: if functions $J_1,\dots,J_m$ have their derivatives in a differential field $\FF'\supset\mathbb C$ of meromorphic functions and are algebraically dependent over $\FF'$, then $\sum_jc_jJ_j\in\FF'$ for some constants $c_j$, not all zero.

\emph{The functions $I_0,\dots,I_n$.} Suppose that they are algebraically dependent over $\FF$. Then there is $h\in\FF$ such that
\[
\frac{\mathrm dh}{\mathrm dx}=x^{p-1}e^{-x}\sum_{j=0}^nc_j(\log x)^j,\qquad (c_0,\dots,c_n)\ne0 .
\]
Since $p$ is irrational, the functions $x^{m+ip}(\log x)^je^{lx}$, with integers $m,i,j,l$ and $j\ge0$, have pairwise different growth as $x\to\infty$. Hence $x$, $\log x$, $x^p$, and $e^x$ are algebraically independent over $\mathbb C$. We expand $h$ in powers of $e^{-x}$ with coefficients in $\mathbb C(x,\log x,x^p)$, and then the coefficient of $e^{-x}$ in powers of $x^p$ with coefficients in $\mathbb C(x,\log x)$. Differentiation maps the term $a\,x^{ip}e^{-lx}$ to $\big(\frac{\mathrm da}{\mathrm dx}+(\frac{ip}x-l)\,a\big)\,x^{ip}e^{-lx}$. The terms with $i=l=1$ give $a\in\mathbb C(x,\log x)$ such that
\begin{equation}\label{eq:risch}
\frac{\mathrm da}{\mathrm dx}+\left(\frac px-1\right)a=\frac1x\sum_{j=0}^nc_j(\log x)^j .
\end{equation}
Consider $a$ as a rational function of $\log x$ over $\mathbb C(x)$. The derivative of a monic irreducible polynomial $\varpi$ in $\log x$ over $\mathbb C(x)$ is a polynomial of lower degree. It is nonzero: if $\varpi=(\log x)^\mu+b\,(\log x)^{\mu-1}+\cdots$, the coefficient of $(\log x)^{\mu-1}$ in the derivative is $\mathrm db/\mathrm dx+\mu/x$, and it does not vanish because $1/x$ has no rational antiderivative. Therefore, if the denominator of $a$ were divisible by $\varpi^\nu$ with $\nu\ge1$ maximal, that of $\mathrm da/\mathrm dx$ would be divisible by $\varpi^{\nu+1}$, contrary to~\eqref{eq:risch}. Hence $a$ is a polynomial in $\log x$. Let $a_m\in\mathbb C(x)\setminus\{0\}$ be its leading coefficient. Comparing coefficients of $(\log x)^m$ gives
\[
\frac{\mathrm da_m}{\mathrm dx}+\Big(\frac px-1\Big)a_m=\frac{c^*}x,\qquad c^*\in\mathbb C .
\]
The rational function $a_m$ has no pole at a point $x_0\ne0$. If $a_m\sim\beta x^\nu$ as $x\to0$, the left-hand side has the term $(\nu+p)\,\beta\,x^{\nu-1}$, which is nonzero because $p\notin\mathbb Q$; hence $\nu\ge0$. Thus $a_m$ is a polynomial in $x$, and the term of highest degree in $-a_m$ is not canceled, a contradiction.

\emph{The function $\log I_0$.} Suppose that $\log I_0,I_1,\dots,I_n$ are algebraically dependent over $\FF(I_0)$. By Ostrowski's theorem, there are constants $c_1,\dots,c_n,c$, not all zero, and $h\in\FF(I_0)$ such that
\[
\frac{\mathrm dh}{\mathrm dx}=\sum_{j=1}^nc_j\frac{\mathrm dI_j}{\mathrm dx}+c\,\frac{\mathrm dI_0/\mathrm dx}{I_0} .
\]
By the first part, $I_0$ is transcendental over $\FF$, and no nonconstant polynomial in $I_0$ over $\FF$ that is monic is constant in $x$. As above, a pole of $h$ as a rational function of $I_0$ would give a pole of order at least $2$ on the left-hand side, whereas the right-hand side has at most a simple pole. Hence $h$ is a polynomial in $I_0$, the left-hand side has no pole, and $c=0$. Write $h=\sum_{i\le m}h_iI_0^i$ with $h_i\in\FF$ and $h_m\ne0$. If $m\ge2$, comparing the coefficients of $I_0^m$ and $I_0^{m-1}$ gives $h_m\in\mathbb C$ and $\frac{\mathrm d}{\mathrm dx}(h_{m-1}+m\,h_m\,I_0)=0$, so $I_0\in\FF$, a contradiction. If $m\le1$, then $h_1\in\mathbb C$ and $h_0+h_1I_0-\sum_jc_jI_j$ is a constant, contrary to the first part.
\end{proof}

\emph{Proof of Theorem~\ref{thm:gamma}.} By~\eqref{eq:M}, $M=p\,x^{-p}I_0$. Differentiating the integral with respect to $p$, we find that $\partial_p^jM$ equals $p\,x^{-p}I_j$ plus a linear combination of $I_0,\dots,I_{j-1}$ with coefficients in $\FF$. Moreover, $\log M=\log I_0-p\log x+\log p$. By~\eqref{eq:gamma-triangular},
\[
\mathfrak D^{j-1}H=-x^{1-p}e^x\,I_j+\widetilde Q_j,\qquad \widetilde Q_j\in\FF(\log I_0,I_0,I_1,\dots,I_{j-1}),\qquad j\ge1 .
\]
By Lemma~\ref{lem:independent}, $H,\mathfrak DH,\dots,\mathfrak D^{n-1}H$ are algebraically independent over $\FF(\log I_0,I_0)$, which contains $x$. Hence $x,H,\dots,\mathfrak D^{n-1}H$ are algebraically independent over $\mathbb C$. This contradicts~\eqref{eq:gamma-identity}, because the coefficients of $P$ at the chosen value of $p$ are complex numbers, not all zero.

It remains to prove the last assertion. Suppose that all functions of $\mathcal B$ are admitted as known functions of $p$. Then an explicit function belongs to the last field of a chain that starts at $\mathcal B$ and whose steps are of types~(a)--(d) of Section~\ref{subsec:tower}. Every step has finite transcendence degree. If the last field has transcendence degree $d$ over $\mathcal B$, any of its elements $z$ is such that $z,z',\dots,z^{(d)}$ are algebraically dependent over $\mathcal B$, so $z$ satisfies an algebraic differential equation with coefficients in $\mathcal B$. By the first assertion, $x_\alpha$ is not explicit. \qed

\appendix

\section{Some Notions of Algebra}\label{app:algebra}

This appendix reviews, with examples, the algebraic concepts used in Sections~\ref{sec:tools}--\ref{sec:noformula}; it contains no new results. All functions depend on a variable $\omega$ and are considered on a small interval or disk where they are analytic.

\subsection{Fields and derivations}\label{app:field}

A \emph{field} is a set in which one can add, subtract, multiply, and divide by nonzero elements according to the usual rules without leaving the set. The number systems $\mathbb Q$, $\mathbb R$, and $\mathbb C$ are fields. In this paper, the elements of our fields are functions. The basic example is $\mathbb C(\omega)$, the field of rational functions such as $\frac{\omega^2+1}{\omega-3}$: sums, products, and quotients of rational functions remain rational functions.

Given a field $\KK$ and a new function $y$, $\KK(y)$ denotes the set of all functions that can be expressed in terms of $y$ and elements of $\KK$ using the four arithmetic operations. For example, $\mathbb C(\omega,e^\omega)$ contains $\frac{\omega e^{2\omega}+1}{e^\omega-\omega}$, but not $e^{\omega^2}$. A field thus makes precise the idea of ``all formulas built from a given collection of functions.''

The derivative of any element of $\mathbb C(\omega,e^\omega)$ remains in $\mathbb C(\omega,e^\omega)$; a field with this closure property is a \emph{differential field}. Not every field of functions is differential: $\mathbb C(\omega,y)$ with $y=\Phi(\omega)$ does not contain $y'$. That is why the derivatives $y',y'',\dots$ are adjoined alongside $y$ in the steps of Section~\ref{subsec:tower}. Whenever $y'$ is already a rational function of $\omega$ and $y$, as for $y=\tan\omega$, nothing extra needs to be adjoined.

\subsection{Algebraic and transcendental functions}\label{app:alg}

A function $y$ is \emph{algebraic} over $\KK$ if it satisfies a nonzero polynomial equation with coefficients in $\KK$. For instance, $y=\sqrt\omega$ is algebraic over $\mathbb C(\omega)$ since $y^2-\omega=0$. Sums, products, quotients, and roots of algebraic functions are again algebraic. A function that is not algebraic is \emph{transcendental}. For example, $e^\omega$ is transcendental over $\mathbb C(\omega)$: in any relation $a_n(\omega)e^{n\omega}+\dots+a_1(\omega)e^\omega+a_0(\omega)=0$ with rational coefficients and $a_n\ne0$, the leading term dominates as $\omega\to+\infty$, so the sum cannot vanish identically.

The derivative of an algebraic function is determined by its defining equation without introducing new functions. From $y^2=\omega$ we obtain $2yy'=1$, so $y'=\frac1{2y}$. In general, if $P(y)=0$ is the polynomial equation of lowest degree, differentiating yields
\[
P^D(y)+P'(y)\,y'=0,\qquad y'=-\frac{P^D(y)}{P'(y)},
\]
where $P^D$ is obtained by differentiating the coefficients of $P$. Thus the derivation on $\KK$ extends uniquely to all functions algebraic over $\KK$.

The set $\overline \KK$ of all functions algebraic over $\KK$ is itself a field, and it is \emph{algebraically closed}: any function algebraic over $\overline \KK$ already lies in $\overline \KK$. The simplest instance is $\overline{\mathbb C}=\mathbb C$: a function $y(\omega)$ satisfying a nonzero polynomial equation with constant coefficients can take only finitely many values and is therefore constant. This fact underpins the final step of our proofs (``$\ell(x)=0$, so $x$ is constant'').

\subsection{Transcendence degree}\label{app:degree}

Functions $y_1,\dots,y_m$ are \emph{algebraically independent} over $\KK$ if no nonzero polynomial $P$ with coefficients in $\KK$ satisfies $P(y_1,\dots,y_m)=0$. The \emph{transcendence degree} of a field $\LL$ over $\KK$ is the largest number of algebraically independent elements in $\LL$ over $\KK$. Like vector-space dimension, it counts the independent new transcendental functions in $\LL$. Over $\KK=\mathbb C(\omega)$:
\begin{itemize}
\item $\KK(\sqrt\omega)$ has degree $0$, since all its elements are algebraic;
\item $\KK(e^\omega)$ has degree $1$, as does $\KK(e^\omega,e^{2\omega},\sqrt{1+e^\omega})$, because the last two functions are algebraic over $\KK(e^\omega)$;
\item $\KK(\log\omega,e^\omega)$ has degree $2$.
\end{itemize}
Just like dimension, transcendence degree is additive in towers: if $\KK\subset \LL\subset \MM$, then the degree of $\MM$ over $\KK$ equals the degree of $\MM$ over $\LL$ plus the degree of $\LL$ over $\KK$. In the chain of Section~\ref{subsec:tower}, the degree of $\KK_{i+1}$ over $\KK_i$ is $0$ for~(a), at most $1$ for~(b), at most $n$ for~(c), and at most $2$ for~(d). That is why~(c) and~(d) require additional work beyond~(b): Propositions~\ref{prop:key-order} and~\ref{prop:key} apply directly only when the transcendence degree is at most $1$.

\subsection{Algebraic curves, places and orders}\label{app:curves}

Consider first rational functions of a single variable $t$ with constant coefficients. Near any point $t_0$, such a function expands as
\[
g=a_\nu\zeta^\nu+a_{\nu+1}\zeta^{\nu+1}+\cdots,\qquad a_\nu\ne0,\qquad \zeta=t-t_0 .
\]
The integer $\nu$ is the order of $g$ at $t_0$: positive at a zero, negative at a pole, and $0$ elsewhere. At $t_0=\infty$ one uses $\zeta=1/t$. For instance, $g=\frac{t^2}{t-1}$ has order $2$ at $0$, $-1$ at $1$, and $-1$ at $\infty$. Their sum is $0$. This holds generally: every nonzero rational function has as many zeros as poles when counted with multiplicity. In particular, a function with no poles has no zeros; applying the same fact to $g-g(t_1)$ for any point $t_1$ shows that $g\equiv g(t_1)$ is constant.

Suppose now that two functions $t$ and $y$ satisfy a polynomial relation, such as
\[
y^2=t^3+1 .
\]
Rational functions of $t$ and $y$ are functions on the algebraic curve defined by this equation, and can again be analyzed locally at every point:
\begin{itemize}
\item \emph{General points.} When $t_0^3\ne-1$, two points of the curve lie above $t_0$, corresponding to the two branches $y=\pm\sqrt{t_0^3+1}$; near each, $y$ is a power series in $\zeta=t-t_0$.
\item \emph{Three ramification points.} When $t_0^3=-1$, a single point lies above $t_0$, with $y=0$. Here $y$ cannot be expanded in $t-t_0$ because of the square root, but $t-t_0$ expands in $y$ beginning with $\frac{y^2}{3t_0^2}$. Choosing $\zeta=y$, $y$ has order $1$ and $t-t_0$ has order $2$.
\item \emph{Infinity.} As $t\to\infty$, $y$ grows like $t^{3/2}$. Setting $\zeta=t/y$ (of order $t^{-1/2}$), every function expands as a Laurent series in $\zeta$, with $t$ of order $-2$ and $y$ of order $-3$; there is one point at infinity.
\end{itemize}
These points are the \emph{places} of the curve, and $\zeta$ is a local parameter. Here $y$ has three simple zeros and one pole of order $3$, so the orders again sum to $0$. This holds for every nonzero function on any algebraic curve and yields property~$(\ast)$ of Section~\ref{subsec:vocabulary}: a function with no poles has no zeros and is therefore constant.

In our proofs, the coefficients $a_n$ are not complex numbers but elements of $\KK$, that is, functions of $\omega$ obtained in earlier steps of the formula. For property~$(\ast)$, this makes no difference: ``constant'' simply means ``element of $\KK$.'' The only change is in differentiation, because the coefficients $a_n$ must also be differentiated, producing the first sum in~\eqref{eq:Dseries}.

\emph{Example.} Take $\KK=\overline{\mathbb C(\omega)}$ and $t=e^\omega$, so $Dt=t$, and consider the point $t_0=\omega\in\KK$. Here $\zeta=t-\omega$ and $D\zeta=t-1=(\omega-1)+\zeta$, which has order $0$ since $\omega-1$ is a nonzero element of $\KK$. Differentiation therefore lowers orders by $1$ at this place; for example, $D(1/\zeta)=-D\zeta/\zeta^2$ has order $-2$.

\subsection{Series with fractional exponents}\label{app:puiseux}

Near a ramification point, an algebraic function of $t$ need not be a power series in $t-t_0$, but it always expands in a fractional root of $t-t_0$. For instance, as $t\to\infty$,
\[
\sqrt{t^3+1}=t^{3/2}\left(1+\frac1{2t^3}-\frac1{8t^6}+\cdots\right).
\]
By Puiseux's theorem, this holds in complete generality: every function algebraic over $\FF(t)$ (for an algebraically closed field $\FF$) expands as a series in decreasing powers of $t^{1/e}$ for some integer $e\ge1$, with coefficients in $\FF$. In Section~\ref{subsec:stepd} we apply this with $t=\xi$ and coefficients algebraic over $\KK(\theta)$, analyzing first the leading power of $\xi$ and then the dependence of its coefficient on $\theta$, thereby avoiding algebraic surface geometry.

\section{Some Notions of Complex Analysis}\label{app:complex}

\subsection{Analytic functions, zeros and poles}\label{app:analytic}

A function of a complex variable is \emph{analytic} in a domain if near each point $x_0$ it equals a convergent power series $\sum_{n\ge0}a_n(x-x_0)^n$. Polynomials, $\exp$, $\sin$, and $\Phi$ are analytic on $\mathbb C$, while $\frac1x$ and $\log x$ are analytic near every $x_0\ne0$. A nonzero analytic function has \emph{isolated} zeros: if $a_\nu$ is the first nonzero coefficient at $x_0$, then the function behaves like $a_\nu(x-x_0)^\nu$ and cannot vanish for $x\ne x_0$ sufficiently close to $x_0$. Consequently, two analytic functions that agree on any nondegenerate interval coincide throughout their common connected domain, which is why our theorems rule out explicitness on \emph{any} interval.

If finitely many negative powers of $x-x_0$ appear in the Laurent series, $x_0$ is a \emph{pole}. A function analytic except for isolated poles is \emph{meromorphic}; in particular, the quotient of two analytic functions is meromorphic.

\subsection{Analytic continuation}\label{app:continuation}

An analytic function defined near a point can often be extended along a curve via overlapping disks, though the result may depend on the path. The basic example is $\log\omega$: starting at $\omega=1$ with $\log1=0$ and circling the origin once returns to $\omega=1$ with value $2\pi i$; similarly, $\sqrt\omega$ returns with the opposite sign. The origin $0$ is a \emph{branch point}.

To make such functions single-valued, one replaces $\Omega=\mathbb C\setminus\{0\}$ by a surface $\widetilde\Omega$ that records the winding angle around $0$. A point of $\widetilde\Omega$ is a pair $(r,\vartheta)$ with $r>0$ and $\vartheta\in\mathbb R$, lying above $re^{i\vartheta}$, with $\vartheta$ and $\vartheta+2\pi$ representing distinct points. This surface is the \emph{universal covering} of $\Omega$; on it, $\log\omega=\log r+i\vartheta$ and $\sqrt\omega$ are single-valued analytic functions.

Section~\ref{sec:algebraic} uses three standard facts:
\begin{enumerate}
\item \emph{Permanence of functional relations.} Any analytic identity holding near a point persists when all functions involved are continued along the same path.
\item \emph{Linear differential equations.} Solutions of a linear differential equation extend analytically along every path on which the coefficients are analytic. This fails for nonlinear equations: $y'=y^2$ has solution $y=\frac1{\omega_1-\omega}$, with a movable pole at $\omega_1$ not visible in the equation.
\item \emph{Algebraic functions.} An algebraic function of $\omega$ takes finitely many values at each point and continues analytically along every path avoiding finitely many singular points. Near any singular point $\omega_0$, it expands in fractional powers of $\omega-\omega_0$ as in Appendix~\ref{app:puiseux}. If it has no zeros, poles, or branch points in $\mathbb C\setminus\{0\}$, then it must be $A\,\omega^\nu$ with $A\in\mathbb C\setminus\{0\}$ and $\nu\in\mathbb Q$: after finitely many circuits around $0$ it returns to its initial value, so $x(\omega^e)$ is a rational function for some integer $e\ge1$ whose only zeros and poles lie at $0$ and $\infty$, hence $A\,\omega^j$.
\end{enumerate}

\section*{Declarations}

\paragraph{Code and data availability.}
No data were used. The manuscript source and the programs listed below are available in the repository
\url{https://github.com/AdrienPortier/implied-volatility-gig-nonexistence}.
\begin{itemize}
\item \texttt{make\_figures.py} produces Figures~\ref{fig:volatility} and~\ref{fig:chi2};
\item \texttt{check\_classification.py} checks numerically the formulas of Theorem~\ref{thm:class}, the asymptotic behavior~\eqref{eq:forward-asymptotics}, and~\eqref{eq:H}.
\end{itemize}

\paragraph{Funding.}
This work received no external funding.

\paragraph{Use of AI tools.}
Claude Opus~5.5 (Anthropic) assisted in the preparation of this work, including the proofs, the programs and the text. The author assumes responsibility for all content.

\end{document}